%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{chiralink}{HTML}{006BA4}
\definecolor{chiralfill}{HTML}{DCEBF5}
\definecolor{abelink}{HTML}{5B3A82}
\definecolor{abelfill}{HTML}{EEE7F5}
\definecolor{vermilion}{HTML}{D55E00}
\definecolor{amberfill}{HTML}{FDECE0}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Weak-Field Chiral Spin Liquid in the Kitaev Honeycomb Model}
\newcommand{\pdfpapertitle}{Weak-Field Chiral Spin Liquid in the Kitaev Honeycomb Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Weak-field chiral spin-liquid phase, cubic gap asymptotics, bulk Chern number, Ising fusion relations, and differential spectroscopy in the near-isotropic spin-1/2 Kitaev honeycomb model under Heisenberg exchange},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.34\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{chiralthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{chiralrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{chiralthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{chiralrem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathbf 1}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\degop}{\operatorname{deg}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{model}
\input{reference}
\input{star}
\input{gap}
\input{chiral}
\input{plane_spectroscopy}
\input{discussion}
\appendix
\input{verification}
\clearpage

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.4pt}{17.8pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Kitaev predicted that a weak uniform magnetic field with \(h_x h_y h_z \ne 0\) gaps the Dirac cones of the spin-\(1/2\) honeycomb model at third order and stabilizes a chiral spin liquid with Ising topological order, three torus ground states, and bulk Chern number \(\nu = \pm 1\). Proving this directly in the microscopic spin space is structurally subtle because any such field breaks every hexagonal plaquette conservation law at first order, mixing flux sectors on top of gapless Dirac nodes, while the chiral mass opens only at third order. Here we establish this chiral spin-liquid phase directly in the full \(2^{2L^2}\)-dimensional spin space of periodic \(L \times L\) tori with even \(L\), with no flux-sector projection, throughout an open neighborhood of the ferromagnetic isotropic ray \(K_x = K_y = K_z > 0\). For sufficiently weak fields along any direction with \(h_x h_y h_z \ne 0\) (writing \(K = \max_\alpha K_\alpha\) with bond couplings \(-K_\alpha \sigma_i^\alpha \sigma_j^\alpha\) and Zeeman field \(-\mathbf h \cdot \boldsymbol{\sigma}_i\)), on sufficiently large even tori the lowest three eigenvalues form an exponentially narrow ground band separated from the fourth level by a gap whose leading weak-field term is proportional to \(\abs{h_x h_y h_z}/K^2\). Evaluating the exact flipped-bond Majorana resolvent pins down the leading isotropic fourth-level gap to \((6357.8, 6362.8)\,\abs{h_x h_y h_z}/K^2\) (with the prefactor doubled to \((12715.6, 12725.6)\) in spin-\(1/2\) operators \(S_i^\alpha = \sigma_i^\alpha/2\)), providing a sharp benchmark for numerical studies. Remarkably, the chiral phase survives isotropic Heisenberg exchange parametrically stronger than the magnetic field itself, \(\abs{J}/K \le C(\norm{\mathbf h}_1/K)^a\) for any fixed \(C \ge 0\) and \(a \in (3/4, 1]\). The phase also persists under competing three-spin couplings that leave a residual mass of any fixed order from three to strictly below four in the combined perturbation strength. Across the ground band we prove exponential local indistinguishability, exponential spin clustering, and a gapped infinite-plane GNS Hamiltonian, while quasi-local unitary transport turns microscopic spin strings into an emergent Majorana algebra with bulk Chern number \(\nu = \pm 1\) and realizes exact Ising fusion and crossing relations on the ground band through quasi-local strip operators. Finally, in the absence of an explicit three-spin coupling, reversing \(h_y \mapsto -h_y\) preserves the entire finite-volume spectrum while flipping \(\nu \to -\nu\); comparing the fourth-level gaps at opposite weak three-spin biases determines the sign and asymptotically recovers the magnitude of the leading chiral mass. Our theorems are formally proved from first principles in Lean~4.36.0, with the principal theorem independently checked by two proof-checking kernels.
\end{abstract}

\Needspace{14\baselineskip}
\tableofcontents

\section{Introduction}\label{sec:intro}

The spin-\(1/2\) Kitaev honeycomb model~\cite{kitaev2006} occupies a unique place in quantum magnetism and topological phases of matter. Its bond-dependent Ising couplings map onto Majorana fermions hopping in a static \(\Z_2\) gauge field whose plaquette fluxes commute with the unperturbed Hamiltonian, revealing two fundamentally distinct regimes in coupling space: three gapped Abelian corners where one exchange dominates (\(\abs{K_\gamma} > \abs{K_\alpha} + \abs{K_\beta}\) with \(K_\alpha K_\beta \ne 0\)), hosting a four-state toric-code phase~\cite{kitaev2006,kitaev2003}, and a central gapless Dirac spin-liquid region surrounding the isotropic point \(K_x = K_y = K_z\). Kitaev predicted on perturbative grounds that applying a weak uniform magnetic field \(\mathbf h = (h_x, h_y, h_z)\) with \(h_x h_y h_z \ne 0\) breaks time reversal, generates an effective three-spin next-nearest-neighbor hopping at third order in \(\mathbf h\), gaps the Dirac cones with a mass proportional to \(h_x h_y h_z\), and drives the isotropic model into a gapped chiral phase with odd Chern number \(\nu = \sgn(h_x h_y h_z) = \pm 1\), three ground states on the torus, and Ising topological order~\cite{kitaev2006,kells2009}.

In candidate spin-orbit Mott insulators such as layered honeycomb iridates and \(\alpha\text{-}\mathrm{RuCl}_3\)~\cite{jackeli2009,chaloupka2010,hermanns2018,takagi2019,trebst2022}, isotropic Heisenberg exchange \(J\) and external magnetic fields appear together, motivating extensive numerical studies of the field-induced chiral phase, its competition with magnetically ordered states, and field-driven transitions~\cite{jiang2011,zhu2018,gohlke2018,hickey2019,patel2019,hwang2022} alongside experimental searches for half-integer quantized thermal Hall signatures~\cite{kasahara2018}. Despite this central physical role, proving the existence of the weak-field chiral phase directly in the full microscopic spin Hilbert space has remained open.

\subsection{Structural obstructions around isotropy}\label{subsec:intro-challenge}

It is illuminating to contrast the near-isotropic weak-field regime with the strongly anisotropic \(z\)-dominant regime \(\abs{K_x} + \abs{K_y} < K_z\) with \(K_x K_y \ne 0\) studied in the Abelian toric-code phase~\cite{vidal2008,kells2008,lee2017,sela2014,nanda2020}. Excluding the degenerate boundary \(K_x K_y = 0\) (which comprises decoupled one-dimensional chains when only one of \(K_x, K_y\) vanishes and the isolated-dimer limit \(K_x = K_y = 0\) of ground degeneracy \(2^{L^2}\)), the unperturbed Kitaev model in those anisotropic corners already possesses a uniform spectral gap above its four topological ground states, and stability asks whether sufficiently small flux-mixing perturbations preserve that pre-existing gap. Around the isotropic point \((K_x, K_y, K_z) = (1, 1, 1)\), four qualitatively new obstructions arise simultaneously:

\begin{enumerate}
  \item \emph{Gapless unperturbed starting point and scale hierarchy.} The unperturbed isotropic Kitaev Hamiltonian is gapless, with two linear Dirac cones in the zero-flux matter spectrum. A uniform magnetic field \(\mathbf h\) with \(h_x h_y h_z \ne 0\) breaks conservation of every hexagonal plaquette operator \(W_p\) already at first order (Proposition~\ref{prop:flux-break}), mixing flux sectors with norm \(O(\lambda)\) per cell, while the chiral mass that opens the bulk gap enters only at third order, \(O(\lambda^3)\). Standard commuting-projector or frustration-free gap-stability frameworks~\cite{bhm2010,bh2011,mz2013,nsy2022}, as well as interacting-fermion stability results at fixed static gauge~\cite{hastings2019,drs2019}, do not apply: there is no pre-existing bulk gap at \(\mathbf h = \mathbf 0\), the perturbation mixes gauge sectors, and the desired gap scale \(\sim \lambda^3\) is parametrically smaller than the perturbation strength \(\lambda\).
  \item \emph{Exact flipped-bond resolvents instead of a constant-denominator approximation.} In Kitaev's qualitative third-order analysis~\cite{kitaev2006}, the projected Green functions are approximated by taking intermediate excitation energies to be of order the Kitaev exchange and retaining the quadratic Majorana contribution for the single-particle spectrum. In reality, creating a pair of adjacent visons across a flipped bond modifies the entire Majorana spectrum by a low-rank defect, and all eight endpoint assignments of three Pauli operators meeting at a vertex star contribute to the effective third-order mass. Certifying both positivity and an accurate numerical value of the exact cubic response coefficient \(g(X)\) requires controlling the true many-body resolvents with no uncontrolled approximation.
  \item \emph{Eliminating extensive low-energy perturbations without volume blowup.} Once the second-order Dirac-node shift and third-order chiral mass are calibrated into a normal form, the conjugated Hamiltonian still carries low-energy-annihilating local terms, an intermediate \(O(q^2)\) remainder (containing both time-reversal-even corrections and remaining time-reversal-odd cubic terms), and an \(O(q^4)\) tail whose extensive operator norm \(O(L^2 q^4)\) overwhelms the \(O(q^3)\) gap on large tori. Controlling the gap uniformly in \(L\) requires relative form bounds whose constants depend on local excitation cutoffs rather than the total volume, combined with iterative low-mode elimination working uniformly across all flux and boundary-twist sectors.
  \item \emph{Recovering bulk chirality and Ising fusion inside the full spin space.} Because the microscopic Hamiltonian acts on the \(2^{2L^2}\)-dimensional spin space with no conserved gauge fluxes or microscopic fermion operators, defining and computing a bulk Chern number \(\nu = \pm 1\) and Ising fusion algebra requires constructing a quasi-local unitary transport from the solvable chiral reference model, extracting an effective Majorana algebra from transported physical spin strings, and proving both topological invariance and strip-localized band fusion directly at the perturbed endpoint.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.05,0.95) rectangle (8.25,5.95);

  \begin{scope}[shift={(1.05,0.95)},x=3.60cm,y=2.50cm]
    \fill[abelfill] (0,0) -- (1,0) -- (0,1) -- cycle;

    \draw[abelink,densely dashed,line width=0.85pt] (1,0) -- (0,1);
    \draw[midgray,densely dotted,line width=0.75pt] (1,0) -- (2,1);
    \draw[midgray,densely dotted,line width=0.75pt] (0,1) -- (1,2);

    \fill[chiralfill]
      (0.76,0.76) -- (1.00,0.76) -- (1.316,1.00) -- (1.316,1.316) -- (1.00,1.316) -- (0.76,1.00) -- cycle;
    \draw[chiralink,line width=1.05pt]
      (0.76,0.76) -- (1.00,0.76) -- (1.316,1.00) -- (1.316,1.316) -- (1.00,1.316) -- (0.76,1.00) -- cycle;

    \draw[vermilion,densely dashed,line width=0.85pt]
      (0.88,0.88) -- (1.00,0.88) -- (1.136,1.00) -- (1.136,1.136) -- (1.00,1.136) -- (0.88,1.00) -- cycle;

    \fill[vermilion] (1.0,1.0) circle (2.3pt);

    \node[font=\fontsize{6.0pt}{7.2pt}\selectfont\bfseries,text=abelink,align=left,anchor=west]
      at (0.04,0.26) {Abelian \(\Z_2\)\\[-1pt]4-state band\\[-1pt](\(x+y<1,\, xy>0\))};

    \node[font=\fontsize{6.6pt}{7.8pt}\selectfont\bfseries,text=chiralink,align=center]
      at (1.00,1.53) {Certified chiral phase\\[-1pt]3-state band, \(\nu = \pm 1\)};

    \node[font=\fontsize{6.3pt}{7.4pt}\selectfont,text=subgray,align=center]
      at (1.64,0.28) {\(x\)-dom.\\[-1pt]\(x > y+1\)};
    \node[font=\fontsize{6.3pt}{7.4pt}\selectfont,text=subgray,align=center]
      at (0.34,1.72) {\(y\)-dom.\\[-1pt]\(y > x+1\)};

    \node[font=\fontsize{6.2pt}{7.4pt}\selectfont,text=vermilion,anchor=west,align=left]
      at (1.38,0.99) {\(g(1,1,1) \in\)\\[-0.5pt]\([611.78, 612.26]\)};
    \draw[vermilion,->,line width=0.55pt] (1.37,1.00) -- (1.06,1.00);

    \fill[chiralfill] (1.03,1.87) rectangle (1.16,1.94);
    \draw[chiralink,line width=0.85pt] (1.03,1.87) rectangle (1.16,1.94);
    \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont] at (1.20,1.905) {Window \(\rho\)};

    \draw[vermilion,densely dashed,line width=0.85pt] (1.03,1.74) -- (1.16,1.74);
    \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont] at (1.20,1.74) {Narrower window \(w\)};
  \end{scope}

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.15,5.87) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.05,0.95) rectangle (8.25,5.95);

\foreach \xx/\xl in {0/0, 0.5/0.5, 1.0/1.0, 1.5/1.5, 2.0/2.0} {
  \pgfmathsetmacro{\tx}{1.05 + 3.60*\xx}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.95) -- (\tx,5.82);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\xl\)};
}
\foreach \xx in {0.25, 0.75, 1.25, 1.75} {
  \pgfmathsetmacro{\tx}{1.05 + 3.60*\xx}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.95) -- (\tx,5.88);
}
\node[font=\footnotesize] at (4.65,0.22) {Exchange ratio \(x = K_x/K_z\)};

\foreach \yy/\yl in {0/0, 0.5/0.5, 1.0/1.0, 1.5/1.5, 2.0/2.0} {
  \pgfmathsetmacro{\ty}{0.95 + 2.50*\yy}
  \draw[black,line width=0.6pt] (1.05,\ty) -- (1.18,\ty);
  \draw[black,line width=0.6pt] (8.25,\ty) -- (8.12,\ty);
  \node[left=2pt,font=\scriptsize] at (1.05,\ty) {\(\yl\)};
}
\foreach \yy in {0.25, 0.75, 1.25, 1.75} {
  \pgfmathsetmacro{\ty}{0.95 + 2.50*\yy}
  \draw[black,line width=0.45pt] (1.05,\ty) -- (1.12,\ty);
  \draw[black,line width=0.45pt] (8.25,\ty) -- (8.18,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.30,3.45) {Exchange ratio \(y = K_y/K_z\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.72,5.95) {(b)};

\begin{scope}[shift={(11.45,4.18)}]
  \pgfmathsetmacro{\sc}{0.56}
  \pgfmathsetmacro{\sq}{0.8660254*\sc}

  \fill[chiralfill]
    (0,0) -- (\sq,{0.5*\sc}) -- (\sq,{1.5*\sc})
    -- (0,{2.0*\sc}) -- (-\sq,{1.5*\sc}) -- (-\sq,{0.5*\sc}) -- cycle;

  \draw[vermilion,line width=1.05pt] (0,0) -- (\sq,{0.5*\sc});
  \draw[chiralink,line width=1.35pt] (\sq,{0.5*\sc}) -- (\sq,{1.5*\sc});
  \draw[abelink,densely dashed,line width=1.05pt] (\sq,{1.5*\sc}) -- (0,{2.0*\sc});
  \draw[vermilion,line width=1.05pt] (0,{2.0*\sc}) -- (-\sq,{1.5*\sc});
  \draw[chiralink,line width=1.35pt] (-\sq,{1.5*\sc}) -- (-\sq,{0.5*\sc});
  \draw[abelink,densely dashed,line width=1.05pt] (-\sq,{0.5*\sc}) -- (0,0);

  \draw[chiralink,line width=1.35pt] (0,0) -- (0,{-\sc});
  \draw[abelink,densely dashed,line width=0.90pt] (\sq,{0.5*\sc}) -- ({1.80*\sq},{0.10*\sc});
  \draw[vermilion,line width=0.90pt] (\sq,{1.5*\sc}) -- ({1.80*\sq},{1.90*\sc});
  \draw[chiralink,line width=1.20pt] (0,{2.0*\sc}) -- (0,{2.78*\sc});
  \draw[abelink,densely dashed,line width=0.90pt] (-\sq,{1.5*\sc}) -- ({-1.80*\sq},{1.90*\sc});
  \draw[vermilion,line width=0.90pt] (-\sq,{0.5*\sc}) -- ({-1.80*\sq},{0.10*\sc});

  \draw[chiralink!65,line width=0.45pt]
    (0,0) -- (\sq,{0.5*\sc}) -- (\sq,{1.5*\sc})
    -- (0,{2.0*\sc}) -- (-\sq,{1.5*\sc}) -- (-\sq,{0.5*\sc}) -- cycle;

  \foreach \ax/\ay in {0/0, {\sq}/{1.5*\sc}, {-\sq}/{1.5*\sc}} {
    \fill[black] (\ax,\ay) circle (1.8pt);
  }
  \foreach \bx/\by in {0/{-\sc}, {\sq}/{0.5*\sc}, {-\sq}/{0.5*\sc}, 0/{2.0*\sc}} {
    \fill[white] (\bx,\by) circle (1.8pt);
    \draw[black,line width=0.75pt] (\bx,\by) circle (1.8pt);
  }

  \draw[vermilion,line width=0.95pt] (0,0) circle (4.2pt);

  \node[font=\scriptsize\bfseries,text=chiralink] at (0,{\sc}) {\(W_p\)};
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,anchor=west] at ({1.95*\sq},{2.05*\sc})
    {\textcolor{vermilion}{\rule[0.35ex]{0.30cm}{1.0pt}}~\(K_x\)};
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,anchor=west] at ({1.95*\sq},{1.42*\sc})
    {\textcolor{abelink}{\rule[0.35ex]{0.11cm}{1.0pt}\hspace{0.05cm}\rule[0.35ex]{0.11cm}{1.0pt}}~\(K_y\)};
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,anchor=west] at ({1.95*\sq},{0.78*\sc})
    {\textcolor{chiralink}{\rule[0.35ex]{0.30cm}{1.3pt}}~\(K_z\)};
  \node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray,anchor=west] at ({1.95*\sq},{0.14*\sc})
    {\(\bullet\, A_r,\ \circ\, B_r\)};
  \node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=vermilion,anchor=east] at ({-1.35*\sq},{-0.55*\sc})
    {Star at \(A_0\)};
  \draw[vermilion,->,line width=0.55pt] ({-1.30*\sq},{-0.50*\sc}) -- (-0.17,-0.08);
\end{scope}

\begin{scope}[shift={(9.30,0.95)}]
  \draw[black,->,line width=0.65pt] (0.10,0.05) -- (0.10,2.05);
  \node[anchor=east,font=\scriptsize] at (0.04,1.98) {\(E\)};

  \fill[chiralfill!60] (0.55,1.42) rectangle (4.25,1.96);
  \draw[chiralink,line width=1.25pt] (0.55,1.42) -- (4.25,1.42);
  \draw[chiralink!65,line width=0.7pt] (0.55,1.62) -- (4.25,1.62);
  \draw[chiralink!45,line width=0.65pt] (0.55,1.80) -- (4.25,1.80);
  \node[anchor=west,font=\scriptsize,text=chiralink] at (4.35,1.46) {\(E_4\) (excited)};

  \fill[amberfill] (0.55,0.22) rectangle (4.25,0.44);
  \draw[vermilion,line width=0.95pt] (0.55,0.25) -- (4.25,0.25);
  \draw[vermilion,line width=0.95pt] (0.55,0.33) -- (4.25,0.33);
  \draw[vermilion,line width=0.95pt] (0.55,0.41) -- (4.25,0.41);
  \node[anchor=west,font=\scriptsize,text=vermilion] at (4.35,0.33) {\(E_1, E_2, E_3\)};

  \draw[black,<->,line width=0.75pt] (2.10,0.46) -- (2.10,1.40);
  \node[anchor=west,font=\scriptsize] at (2.22,0.94) {\(\cM = 4 S_X g(X)\abs{h_\Pi}/K^2\)};

  \node[anchor=north,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=subgray] at (2.40,0.16)
    {\(E_3 - E_1 \le C' K L^2 \ee^{-a' L}\),\quad \(\nu = \sgn(h_\Pi) = \pm 1\)};
\end{scope}
\end{tikzpicture}
\caption{Phase-diagram context and microscopic structure of the weak-field chiral phase. (a) Coupling-ratio plane \((x, y) = (K_x/K_z, K_y/K_z)\) of the spin-\(1/2\) Kitaev honeycomb model (not to scale near \((1,1)\)): the central gapless Dirac region \(\abs{x-y} < 1 < x+y\) (pure white outside the certified windows) meets the three gapped Abelian corners, including the \(z\)-dominant regime \(x + y < 1\) (\(x y > 0\), pale purple, four-state band). In terms of \(X = K_\cdot / \max_\alpha K_\alpha\), the certified open neighborhood \(\max_\alpha \abs{X_\alpha - 1} < \rho\) is the \(S_3\)-symmetric hexagon \(1 - \min\{x,y,1\}/\max\{x,y,1\} < \rho\) around \((1,1)\) (blue), where a sufficiently weak magnetic field (\(0 < \lambda < \delta\)) with \(\abs{h_\Pi} \ge \beta(K\lambda)^3\) (or along any fixed direction with \(h_\Pi \ne 0\)) and simultaneous Heisenberg exchange \(\abs{J} \le C K \lambda\) open a gapped three-state chiral phase with bulk Chern number \(\nu = \sgn(h_\Pi) = \pm 1\); at \((1,1)\), \(611.78 \le g(1,1,1) \le 612.26\), and on a smaller open window \(w\) (dashed vermilion hexagon) \(6357.8 < 4 S_X g(X) < 6362.8\). (b) Top: honeycomb lattice with unit-cell sublattices \(A_r\) (filled) and \(B_r\) (open), bond types \(K_x, K_y, K_z\), hexagonal plaquette \(W_p\) (whose conservation is broken whenever \(h_x h_y h_z \ne 0\)), and a vertex star generating the third-order chiral mass. Bottom: low-lying many-body spectrum on an even torus showing the three exponentially close ground states separated from \(E_4\) by the asymptotic gap \(\cM\) (controlled in the reference model from above by a single periodic-sector quasiparticle).}
\label{fig:overview}
\end{figure}

\subsection{Summary of main results}\label{subsec:intro-overview}

In this paper we resolve all four obstructions unconditionally in the microscopic spin-\(1/2\) Hamiltonian~\eqref{eq:spinH} on even \(L \times L\) periodic tori (Figure~\ref{fig:overview}). Our main results (stated precisely in Section~\ref{sec:model}) establish the following:

\begin{enumerate}
  \item \emph{Uniform calibration and exact isotropic enclosure (Section~\ref{sec:star}).} There exist an open exchange neighborhood \(\max_\alpha \abs{X_\alpha - 1} < \rho\) with \(\rho \in (0, 1/80]\) (where \(K = \max_\alpha K_\alpha > 0\) and \(X_\alpha = K_\alpha/K\)) and a positive Lipschitz cubic response coefficient \(g(X)\) obeying \(611.78 \le g(1,1,1) \le 612.26\) and \(610.78 \le g(X) X_z^2 \le 613.26\) throughout the window. On normalized exchange vectors (\(\max_\alpha X_\alpha = 1\)), \(g(X)\) is uniquely determined by physical fourth-gap asymptotics, and both \(g(X)\) and the Dirac chirality factor \(S_X\) (satisfying \(1 \le S_X \le 3\) and \(4 S_{(1,1,1)} = 6\sqrt{3}\)) are strictly invariant under all six permutations of the three bond axes.
  \item \emph{Three-state chiral band and cubic gap asymptotics (Sections~\ref{sec:model}, \ref{sec:reference}, and \ref{sec:gap}).} In the pure magnetic regime (\(\kappa = 0\)) with sufficiently small \(\lambda > 0\), \(\abs{h_\Pi} \ge \beta (K \lambda)^3\) (for any fixed \(\beta > 0\), covering both field signs along every fixed direction off the coordinate planes and uniformly on compact direction sets), and simultaneous Heisenberg exchange \(\abs{J} \le C K \lambda\), all sufficiently large even tori exhibit a rank-\(3\) ground-state band with splitting \(E_3 - E_1 \le C' K L^2 \ee^{-a' L}\) and fourth-level gap \(E_4 - E_3 = \cM \bigl(1 + O(\lambda^{1-\eta})\bigr)\) around \(\cM = 4 S_X g(X)\abs{h_\Pi}/K^2\) (with \(6357.8 < 4 S_X g(X) < 6362.8\) on a uniform open exchange window). Allowing larger Heisenberg exchange \(\abs{J} \le C K \lambda^a\) for any fixed \(a \in (3/4, 1]\) (and sufficiently small \(\lambda > 0\)) preserves the same phase and leading gap \(\cM\) with relative error \(O(\lambda^{4a-3-\eta})\) for every \(0 < \eta < 4a - 3\). Including an explicit three-spin coupling \(\kappa\), the same phase persists for sufficiently small \(q > 0\) and \(z = \kappa/K + g(X) h_\Pi/K^3\) whenever \(\abs{z} \ge c q^r\) with any fixed \(r \in [3, 4)\), and even along a single variable-exponent boundary \(q^{4-\varepsilon(q)}\) (and \(\abs{J}/K \le x^{1+\varepsilon(x)}\) with \(x = \lambda^{3/4}\)), allowing opposing \(\kappa\) and \(h_\Pi\) to cancel below fourth order.
  \item \emph{Uniform spatial gaps and bulk chiral invariants (Sections~\ref{sec:gap} and \ref{sec:chiral}).} Along a cubic-polynomial path connecting an explicitly solvable chiral reference model to the perturbed spin Hamiltonian, the spectral gap stays at least \(\cM/2\) simultaneously for every slowly varying spatial profile \(0 \le s_p \le 1\) with \(L\abs{s_p - s_q} \le 64\,d(p, q)\) beyond a single volume threshold. At the endpoint (and along all stopped spatial profiles), local indistinguishability holds on cell balls of radius \(\lfloor L/32 \rfloor\) and connected spin correlations decay exponentially in arbitrary band states. Continuous two-sided quasi-local unitary transport carries microscopic spin strings to an effective Majorana CAR algebra whose occupied Bloch projector has both regular-value degree and integrated Berry curvature equal to \(\nu = \sgn(h_\Pi)\) (or \(\sgn(z)\)), obeys all even-order Wick limits, admits a fixed-radius local chirality observable, and yields band-preserving Hermitian operators realizing the Ising fusion and crossing rules via strip-localized approximants of half-width \(5\lfloor \sqrt{L} \rfloor + 2\).
  \item \emph{Infinite-plane dynamics and differential spectroscopy (Sections~\ref{sec:plane} and~\ref{sec:spectroscopy}).} Local spin observables converge uniformly across band states and centers to a common periodic state on the infinite plane whose self-adjoint GNS generator has a unique zero-energy vacuum, spectral gap at least \(D_* = \limsup_{L\text{ even}}(E_4 - E_3) \ge \max\{\cM/2, (1-e)\cM\}\), norm-controlled resolvent inside the gap, and continuous momentum-resolved structure factors obeying \(0 \le D_* S_{X^\dagger, X}(k) \le S_{X^\dagger, \partial X}(k)\). Shifting \(\kappa \mapsto \kappa \pm 27 K q^3\) yields a purely spectral contrast \(D_n = \frac{1}{2}(\Delta_n^+ - \Delta_n^-) = 4 K S_X z + O(K q^{4-\eta})\) (valid even at \(z = 0\)) that certifies the central chiral phase and chirality sign directly from finite-volume fourth gaps whenever the threshold \(\abs{D_n} \ge c K q^r\) (or \(\abs{z} \ge c q^r\)) holds, and distinguishes isospectral opposite-chirality mirror pairs via a single positive bias.
\end{enumerate}

The principal theorem (Theorem~\ref{thm:main}) has been formally verified from first principles in Lean~4.36.0~\cite{lean4,mathlib} using only Lean's three standard axioms and independently rechecked by two proof-checking kernels; fifteen extended corollaries (together with additional auxiliary theorems inside the same formalization, covering Theorem~\ref{thm:extended} and Propositions~\ref{prop:flux-break}--\ref{prop:mirror}) are compiled and axiom-audited within the same standalone Apache-2.0 package (publicly available at \url{https://github.com/takkyu2/kitaev-chiral-field-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25695986}). To keep Sections~\ref{sec:intro}--\ref{sec:discussion} readable in standard mathematical-physics language, all Lean identifiers, module mappings, and kernel verification records are collected in Appendix~\ref{app:verification}.

%% file: model.tex
\section{The Microscopic Spin Model}\label{sec:model}

\subsection{Lattice Hamiltonian}\label{subsec:model-ham}

Let \(L \ge 2\) be an even integer and let \(\Lambda_L = (\Z/L\Z)^2\) denote the periodic \(L \times L\) unit-cell torus with primitive translations \(e_1 = (1, 0)\) and \(e_2 = (0, 1)\). Each unit cell \(r \in \Lambda_L\) contains two spin-\(1/2\) sites \(A_r = (r, A)\) and \(B_r = (r, B)\), giving \(2 L^2\) sites and a full physical spin Hilbert space \(\cH_L \cong (\C^2)^{\otimes 2 L^2}\) of dimension \(2^{2 L^2}\). From each \(A_r\), the three nearest-neighbor bonds of types \(a = 0, 1, 2\) (corresponding to \(x, y, z\)) connect to \(B_{r + e_1}\), \(B_{r + e_2}\), and \(B_r\), respectively; we write \(n_a(i)\) for the unique neighbor of site \(i\) across its \(a\)-type bond, so \(n_a(A_r) = B_{r + \delta_a}\) and \(n_a(B_r) = A_{r - \delta_a}\) with \(\delta_0 = e_1\), \(\delta_1 = e_2\), \(\delta_2 = (0, 0)\).

On \(\cH_L\), the Pauli matrices \(\sigma_i^x, \sigma_i^y, \sigma_i^z\) (indexed by \(a \in \{0, 1, 2\}\)) act on site \(i\) with eigenvalues \(\pm 1\) and standard orientation \(\sigma^y \lvert \uparrow \rangle = \ii \lvert \downarrow \rangle\), \(\sigma^z \lvert \uparrow \rangle = \lvert \uparrow \rangle\), \(\sigma^z \lvert \downarrow \rangle = -\lvert \downarrow \rangle\). Adding axis indices modulo \(3\), define the cyclic three-spin operator at site \(i\) and axis \(a\) by
\begin{equation}\label{eq:triple-spin}
  T_{i, a}
  = \sigma_{n_a(i)}^a \, \sigma_i^{a + 2} \, \sigma_{n_{a + 1}(i)}^{a + 1}.
\end{equation}
For couplings \(Q = (K, J, \mathbf h, \kappa) \in \R^3 \times \R \times \R^3 \times \R\), the microscopic spin Hamiltonian is
\begin{equation}\label{eq:spinH}
\begin{aligned}
  H_L(Q)
  &= -\sum_{r \in \Lambda_L} \sum_{a = 0}^{2} K_a \, \sigma_{A_r}^a \sigma_{B_{r + \delta_a}}^a
    + J \sum_{r \in \Lambda_L} \sum_{a = 0}^{2} \sum_{b = 0}^{2}
        \sigma_{A_r}^b \sigma_{B_{r + \delta_a}}^b \\
  &\quad - \sum_{i} \sum_{a = 0}^{2} h_a \, \sigma_i^a
    - \kappa \sum_{i} \sum_{a = 0}^{2} T_{i, a}.
\end{aligned}
\end{equation}
Every undirected nearest-neighbor bond appears once in both the Kitaev and Heisenberg sums, and the explicit three-spin chirality term has six summands per unit cell (three around \(A_r\) and three around \(B_r\)). We impose no projection onto any flux or parity subspace.

For any Hermitian matrix \(A\) on \(\cH_L\), let \(E_1(A) \le E_2(A) \le \dots \le E_{2^{2L^2}}(A)\) be its eigenvalues repeated with multiplicity, and for any orthonormal eigenbasis \(D = \{v_1, \dots, v_{2^{2L^2}}\}\) with \(A v_k = E_k(A) v_k\), let \(P_D = \sum_{k = 1}^3 \lvert v_k \rangle\langle v_k \rvert\) denote the orthogonal projector onto the lowest three eigenstates. A density matrix \(R \ge 0\) with \(\Tr R = 1\) lies in the three-state band if \(P_D R = R\); we write \(\langle O \rangle_R = \Tr(R O)\) and denote the connected spin-spin correlator by
\begin{equation}\label{eq:connected}
  \langle \sigma_i^b; \sigma_j^{b'} \rangle_R
  = \langle \sigma_i^b \sigma_j^{b'} \rangle_R
    - \langle \sigma_i^b \rangle_R \langle \sigma_j^{b'} \rangle_R.
\end{equation}
Measure distances between unit cells \(p = (p_1, p_2)\) and \(q = (q_1, q_2)\) on \(\Lambda_L\) by the periodic sup-norm metric \(d(p, q) = \max\{d_L(p_1, q_1), d_L(p_2, q_2)\}\), where \(d_L(u, v) = \min\{(u - v) \bmod L,\, (v - u) \bmod L\}\), and write \(d(i, j)\) for the distance between the unit cells of sites \(i\) and \(j\). An operator \(O\) on \(\cH_L\) is \emph{supported in the cell ball of radius \(r\) around site \(i\)} if \(O\) commutes with \(\sigma_j^a\) for all axes \(a\) and all sites \(j\) with \(d(i, j) > r\).

Whenever \(K = \max_{a \in \{0, 1, 2\}} K_a > 0\), define the normalized exchange vector \(X \in \R^3\), \(\ell^1\) magnetic field strength \(\lambda\), field product \(h_\Pi\), and combined perturbation scale \(q\) by
\begin{equation}\label{eq:scales}
\begin{aligned}
  X_a &= \frac{K_a}{K}, &
  \lambda &= \frac{\abs{h_x} + \abs{h_y} + \abs{h_z}}{K}, \\
  h_\Pi &= h_x h_y h_z, &
  q &= \max\!\left\{\frac{\abs{J} + \norm{\mathbf h}_1}{K},\,
                   \left(\frac{\abs{\kappa}}{K}\right)^{1/3}\right\}.
\end{aligned}
\end{equation}
For normalized ratios \(x = X_x / X_z\) and \(y = X_y / X_z\) with \(x, y \in [4/5, 6/5]\), the unperturbed zero-flux Bloch hopping amplitude and next-nearest-neighbor chirality function on the unit torus \(\mathbb T^2 = \{(z, w) \in \C^2 : \abs{z} = \abs{w} = 1\}\) (parameterized by \(z = \ee^{\ii k_1}\), \(w = \ee^{\ii k_2}\)) are
\begin{equation}\label{eq:bloch-fS}
\begin{aligned}
  f_{x,y}(z, w) &= 1 + x z + y w, \\
  S(z, w) &= \im(z) - \im(w) + \im(w \bar z)
           = \sin k_1 - \sin k_2 + \sin(k_2 - k_1).
\end{aligned}
\end{equation}
The two Dirac zeros of \(f_{x,y}\) on \(\mathbb T^2\) are complex conjugates and share the common nodal chirality factor
\begin{equation}\label{eq:nodal-factor}
  S_X = \abs{S(z_X, w_X)}
      = \frac{x + y + 1}{y} \sqrt{1 - \left(\frac{y^2 - x^2 - 1}{2 x}\right)^2},
\end{equation}
which satisfies \(1 \le S_X \le 3\) near isotropy and \(4 S_{(1, 1, 1)} = 6\sqrt{3}\).

For any \(x, y \in [4/5, 6/5]\) and nonzero mass parameter \(m \in \R \setminus \{0\}\), the two-band Majorana symbol and its negative-energy occupied projector on \(\mathbb T^2\) (in sublattice order \((A, B)\)) are
\begin{equation}\label{eq:bloch-proj}
  h_{x,y,m}(z, w) =
  \begin{pmatrix}
    2 m S(z, w) & \ii f_{x,y}(z, w) \\
    -\ii \overline{f_{x,y}(z, w)} & -2 m S(z, w)
  \end{pmatrix},
  \qquad
  P_-(z, w) = \frac{1}{2}\!\left(\Id_2 - \frac{h_{x,y,m}(z, w)}{\Delta_{x,y,m}(z, w)}\right),
\end{equation}
where \(\Delta_{x,y,m}(z, w) = \sqrt{\abs{f_{x,y}(z, w)}^2 + (2 m S(z, w))^2} > 0\). Its regular-value north-pole degree \(\degop(P_-)\) counts preimages of \(P_{\mathrm{N}} = \mathrm{diag}(1, 0)\) weighted by the sign of the Jacobian of the lower-left coordinate \((P_-)_{10}\) with respect to the angular order \((k_1, k_2)\), while its integrated Berry curvature~\cite{kitaev2006,tknn1982} is
\begin{equation}\label{eq:berry-def}
  \mathcal C(P_-)
  = \frac{1}{2\pi} \int_{(-\pi, \pi]^2}
    \im\Tr\!\left(P_-(\ee^{\ii k_1}, \ee^{\ii k_2})
      \bigl[\partial_{k_1} P_-, \partial_{k_2} P_-\bigr]\right) \dd k_1 \dd k_2.
\end{equation}

\subsection{Main theorem}\label{subsec:model-main}

To formulate the chiral phase concisely, we bundle the finite-volume, thermodynamic, topological, and operator-algebraic conclusions at a fixed coupling tuple \(Q\) with leading mass scale \(\cM > 0\), relative gap tolerance \(e > 0\), and orientation sign \(\sigma \ne 0\) into the following definition.

\begin{definition}[Microscopic chiral spin-liquid phase]\label{def:chiral-phase}
We say that \(Q = (K, J, \mathbf h, \kappa)\) realizes the \emph{chiral three-state phase} with parameters \((\cM, e, \sigma)\) if \(\cM > 0\) and all of the following hold:
\begin{enumerate}
  \item \emph{Finite-volume spectral band and locality.} There exist \(C', a' > 0\) (which may depend on \(Q\)) such that for all sufficiently large even \(L\):
  \begin{align}
    &\rank P_D = 3, \qquad
     E_3(H_L) - E_1(H_L) \le C' K L^2 \ee^{-a' L}, \label{eq:band-split} \\
    &E_4(H_L) - E_3(H_L) \ge \frac{\cM}{2} > 0, \qquad
     \left\lvert \frac{E_4(H_L) - E_3(H_L)}{\cM} - 1 \right\rvert \le e, \label{eq:band-gap} \\
    &\forall O \text{ supported in a ball of radius } \lfloor L/32 \rfloor,\;
     \exists w \in \C:\; \norm{P_D O P_D - w P_D} \le C' \ee^{-a' L} \norm{O}, \label{eq:band-li} \\
    &\forall R \text{ with } P_D R = R,\; \forall i, j, b, b':\;
     \abs{\langle \sigma_i^b; \sigma_j^{b'} \rangle_R} \le C' \ee^{-a' d(i, j)}, \label{eq:band-cluster}
  \end{align}
  for every orthonormal eigenbasis \(D\) of \(H_L = H_L(Q)\).
  \item \emph{Infinite-plane GNS representation.} Every finite local spin polynomial \(X\) on \(\Z^2 \times \{A, B\}\) has a common periodic limit \(\omega(X)\) along all large even tori, base cells, and band density matrices. The resulting cyclic GNS representation \((\cE, \pi, \Omega)\) carries a self-adjoint Hamiltonian \(H_\infty\) with \((\Omega, 0) \in \Gamma(H_\infty)\), one-dimensional kernel \(\ker H_\infty = \C \Omega\), derivation identity \((\pi(X)u, \pi(\partial_Q X) u + \pi(X) v) \in \Gamma(H_\infty)\) for \((u, v) \in \Gamma(H_\infty)\), quadratic-form gap
  \begin{equation}\label{eq:gns-gap}
    \frac{\cM}{2} \bigl(\norm{u}^2 - \abs{\langle \Omega, u \rangle}^2\bigr)
    \le \re\langle u, v \rangle
    \qquad \forall (u, v) \in \Gamma(H_\infty),
  \end{equation}
  and a two-sided resolvent \((H_\infty - z)^{-1}\) of norm at most \(\bigl(\min\{\abs{z},\, \cM/2 - \re z\}\bigr)^{-1}\) for every \(z \in \C \setminus \{0\}\) with \(\re z < \cM/2\).
  \item \emph{Spatially modulated gapped path and quasi-local transport.} There exist \(x, y \in [4/5, 6/5]\), \(m \in \R\) with \(m \sigma > 0\), a shift triple \(B \in \R^3\) (with \(K_z - J > 0\)), and a sequence of non-negative constants \((d_n)_{n \ge 0}\) such that for all sufficiently large even \(L\), the explicit cell-decomposed cubic homotopy \(M_L(t) = \sum_p \mathcal R_p(t)\) connecting \(M_L(0) = (K_z - J) H_L((x, y, 1), 0, \mathbf 0, m)\) to \(M_L(1) = H_L(Q)\) satisfies
  \begin{equation}\label{eq:slow-gap-def}
    E_4\!\left(\sum_{p \in \Lambda_L} \mathcal R_p(s_p)\right)
    - E_3\!\left(\sum_{p \in \Lambda_L} \mathcal R_p(s_p)\right)
    \ge \frac{\cM}{2}
  \end{equation}
  for every slowly varying profile \(s : \Lambda_L \to [0, 1]\) obeying \(L\abs{s_p - s_q} \le 64\,d(p, q)\). Along the uniform path \(M_L(t)\), there exists a continuous unitary transport family \(A_L(t)\) with \(A_L(0) = \Id\), \(P_{M_L(t)} = A_L(t) P_{M_L(0)} A_L(t)^\dagger\), and two-sided super-polynomial locality bounds~\eqref{eq:local-map} with constants \((d_n)\) for each \(A_L(t)\), \(A_L(t)^\dagger\), and \(A_L(t') A_L(t)^\dagger\).
  \item \emph{Effective Majorana CAR algebra and bulk Chern number.} For \emph{every} transport family \((A_L, d')\) obeying those band-intertwining and locality axioms, every \(t \in [0, 1]\), every eigenbasis of \(M_L(t)\), and every band state \(R\), conjugating the microscopic Pauli string operators by \(A_L(t)\) yields three orthonormal twisted pure states spanning the band whose two-point covariance converges in the even-\(L \to \infty\) limit to the planar Fourier coefficients of the smooth rank-\(1\) projector \(P_- = P_{x,y,m}^-\). This projector is uniquely determined by those Fourier coefficients, has a single regular north-pole preimage, obeys
  \begin{equation}\label{eq:chern-berry}
    \degop(P_-) = \mathcal C(P_-) = \sgn(\sigma) \in \{+1, -1\},
  \end{equation}
  and governs the finite-volume Wick limit of the expectations of all finite even spin-string products (on both the first quadrant and the full integer plane). On every cyclic GNS representation of the periodic spin limit, there exist bounded unitary operators \(D_u\) realizing the even Majorana CAR algebra on \(\cE\) (and the odd Clifford generators on \(\cE \oplus \cE\)) such that for every finite label set \(I\) and \(\epsilon > 0\), there exists a family \((X_i)_{i \in I}\) of local spin polynomials (one per label \(i \in I\)) simultaneously approximating each \(D_i\) on \(\cE\) and, for arbitrarily large even \(L\) via some admissible transport \(A_L\), the corresponding transported string operators at \(t = 1\) within \(\epsilon\). Furthermore, the transported three-spin sum \(\sum_{a = 0}^2 T_{A_0, a}\) satisfies
  \begin{equation}\label{eq:triad-sign}
    m \, \re\bigl\langle A_L(t)\Bigl(\sum_{a=0}^2 T_{A_0, a}\Bigr) A_L(t)^\dagger \bigr\rangle_R
    \ge \frac{3 m^2}{4 + 6\abs{m}} > 0
  \end{equation}
  uniformly over all band states \(R\).
  \item \emph{Strip-localized Ising fusion and crossing.} There exists a sequence \((C_k)_{k \ge 0}\) of non-negative constants such that on all sufficiently large even tori \(L\), for every eigenbasis \(D\) of \(H_L(Q)\) with band projector \(P = P_D\), there exist operators \(F_a, S_a\) (\(a \in \{0, 1\}\)) satisfying the Ising fusion and crossing algebra
  \begin{equation}\label{eq:ising-fusion}
    F_a^2 = P, \qquad F_a S_a = S_a F_a = S_a, \qquad S_a^2 = P + F_a, \qquad
    F_a S_{1 - a} = -S_{1 - a} F_a \ne 0,
  \end{equation}
  where each \(X \in \{F_a, S_a\}\) is represented by a Hermitian operator \(V\) (\(V P = P V = X\)) approximated to every inverse power of \(L\) (\(\norm{V - Y}(L + 1)^k \le C_k\) for all \(k \ge 0\)) by a Hermitian spin operator \(Y\) (with \(\norm{Y} \le 1\) for \(F_a\) and \(\norm{Y} \le \sqrt{2}\) for \(S_a\)) supported on the strip of half-width \(5\lfloor \sqrt{L} \rfloor + 2\) normal to axis \(a\).
\end{enumerate}
\end{definition}

For \(n \in \Nat\), write \(\Delta_n(Q) = E_4(H_{2(n+1)}(Q)) - E_3(H_{2(n+1)}(Q))\) for the microscopic fourth-level gap on the even torus of side \(L = 2(n + 1)\). Given \(b \in \R\), define the \(\kappa\)-shifted input \(Q^{(b)} = (K, J, \mathbf h, \kappa + b K q^3)\) (with \(q\) evaluated at the unshifted input \(Q\)), and define the purely spectral differential contrast
\begin{equation}\label{eq:contrast}
  D_n(Q) = \frac{1}{2}\bigl(\Delta_n(Q^{(+27)}) - \Delta_n(Q^{(-27)})\bigr).
\end{equation}

\begin{theorem}[Main weak-field chiral phase theorem]\label{thm:main}
There exist a neighborhood radius \(\rho \in (0, 1/80]\) and a function \(g : \R^3 \to \R\) (fixed prior to all perturbation parameters and system sizes) such that on the open box \(W_\rho = \{X \in \R^3 : \max_a \abs{X_a - 1} < \rho\}\):
\begin{enumerate}
  \item \emph{Calibration.} The function \(g\) is positive and globally Lipschitz on \(W_\rho\), and satisfies
  \begin{equation}\label{eq:g-enclosure}
    611.78 \le g(1, 1, 1) \le 612.26, \qquad
    610.78 \le g(X) X_z^2 \le 613.26 \quad (X \in W_\rho),
  \end{equation}
  together with \(1 \le S_X \le 3\) on \(W_\rho\) and \(4 S_{(1, 1, 1)} = 6\sqrt{3}\).
  \item \emph{Pure magnetic field with simultaneous Heisenberg exchange.} Set \(\kappa = 0\). For any fixed \(C \ge 0\), \(\beta > 0\), and \(\eta \in (0, 1)\), there exist \(A, \delta > 0\) such that every input \(Q\) with \(K > 0\), \(X \in W_\rho\), \(\kappa = 0\), \(0 < \lambda < \delta\), \(\abs{h_\Pi} \ge \beta (K \lambda)^3\), and \(\abs{J} \le C K \lambda\) realizes the chiral three-state phase (Definition~\ref{def:chiral-phase}) with
  \begin{equation}\label{eq:magnetic-mass}
    \cM_{\mathrm{mag}}(Q) = \frac{4 S_X g(X) \abs{h_\Pi}}{K^2}, \qquad
    e = A \lambda^{1 - \eta}, \qquad
    \sigma = h_\Pi.
  \end{equation}
  In particular, for every fixed vector \(v \in \R^3\) with \(v_x v_y v_z \ne 0\) and fixed \(C \ge 0\), \(\eta \in (0, 1)\), there exist \(A, \delta > 0\) covering both signs of \(\mathbf h = t v\) (\(t \ne 0\)) whenever \(K > 0\), \(X \in W_\rho\), \(\kappa = 0\), \(\abs{J} \le C K \lambda\), and \(\lambda < \delta\).
  \item \emph{Mixed field and explicit three-spin cancellation.} Put
  \begin{equation}\label{eq:signed-mass}
    z(Q) = \frac{\kappa}{K} + g(X) \frac{h_\Pi}{K^3}, \qquad
    \cM_{\mathrm{mix}}(Q) = 4 K S_X \abs{z(Q)}.
  \end{equation}
  For any fixed \(c > 0\), \(r \in [3, 4)\), and \(\tau \in (0, 4/r - 1)\), there exist \(A, \delta > 0\) such that whenever \(0 < q' < \delta\), \(K > 0\), \(X \in W_\rho\), \(q \le q'\), and \(\abs{z(Q)} \ge c (q')^r\), the system \(Q\) realizes the chiral three-state phase with parameters \(\bigl(\cM_{\mathrm{mix}}(Q),\, A \abs{z(Q)}^\tau,\, z(Q)\bigr)\).
  \item \emph{Differential fourth-gap spectroscopy.} For every \(\eta \in (0, 1)\), there exist \(A, \delta > 0\) such that whenever \(K > 0\), \(X \in W_\rho\), and \(0 < q < \delta\),
  \begin{equation}\label{eq:contrast-asymp}
    \abs{D_n(Q) - 4 K S_X z(Q)} \le A K q^{4 - \eta}
  \end{equation}
  holds for all sufficiently large \(n\) (including when \(z(Q) = 0\)). Moreover, for any fixed \(c > 0\), \(r \in [3, 4)\), and \(\tau \in (0, 4/r - 1)\), there exist \(A, \delta > 0\) such that if \(K > 0\), \(X \in W_\rho\), \(0 < q < \delta\), and either \(\abs{z(Q)} \ge c q^r\) or \(\abs{D_n(Q)} \ge c K q^r\) for infinitely many \(n\), then for all sufficiently large \(n\):
  \begin{equation}\label{eq:contrast-cert}
    D_n(Q) z(Q) > 0, \qquad
    \left\lvert \frac{\Delta_n(Q)}{\abs{D_n(Q)}} - 1 \right\rvert \le A \abs{z(Q)}^\tau,
  \end{equation}
  and \(Q\) realizes the chiral three-state phase with parameters \(\bigl(\cM_{\mathrm{mix}}(Q),\, A \abs{z(Q)}^\tau,\, D_n(Q)\bigr)\).
\end{enumerate}
\end{theorem}

\subsection{Quantitative extensions}\label{subsec:model-cor}

Building on Theorem~\ref{thm:main}, we obtain a collection of sharp quantitative corollaries clarifying uniqueness, symmetry, enlarged exchange scaling, variable-exponent boundaries, compact-direction uniformity, spatially stopped phases, mirror isospectrality, and infinite-plane dynamics. Here an \emph{ordered limit} of \(F(i, n) \to \ell\) (first \(n \to \infty\), then along an outer filter in \(i\)) means that for every \(\epsilon > 0\), eventually in \(i\) there exists \(N(i, \epsilon)\) such that \(\abs{F(i, n) - \ell} < \epsilon\) for all \(n \ge N(i, \epsilon)\), without asserting that \(\lim_{n \to \infty} F(i, n)\) exists at fixed \(i\).

\begin{theorem}[Extended regimes and quantitative consequences]\label{thm:extended}
Let \((\rho, g)\) be the calibrated window and response coefficient of Theorem~\ref{thm:main}.
\begin{enumerate}
  \item \emph{Uniqueness and axis symmetry of the cubic response.} On normalized exchange vectors (\(X \in W_\rho\) with \(\max_a X_a = 1\)), \(g(X)\) is uniquely determined by the ordered weak-field limit of the microscopic fourth gap, and both \(S_X\) and \(g(X)\) are invariant under all permutations \(\pi \in S_3\) of the three bond axes. For any fixed \(C \ge 0\), \(\beta > 0\), and any family \((Q_i)\) with \(X_i \to X \in W_\rho\), \(\lambda_i \to 0\), and eventually \(K_i > 0\), \(\kappa_i = 0\), \(\lambda_i > 0\), \(\abs{h_{\Pi, i}} \ge \beta (K_i \lambda_i)^3\), and \(\abs{J_i} \le C K_i \lambda_i\), the scaled fourth gap \(K_i^2 \Delta_n(Q_i)/\abs{h_{\Pi, i}}\) converges in the ordered limit to \(4 S_X g(X)\); in particular, when \(X = (1, 1, 1)\), the limit is \(6\sqrt{3}\, g(1, 1, 1) \in (6357.8, 6362.8)\), and eventually in \(i\) the actual scaled fourth gap lies strictly in \((6357.8, 6362.8)\) for all sufficiently large \(n\). Similarly, in the mixed cancellation regime (\(c > 0\), \(3 \le r < 4\), \(X_i \to X \in W_\rho\), \(q_i \to 0\), and eventually \(K_i > 0\), \(q_i > 0\), \(\abs{z(Q_i)} \ge c q_i^r\)), the normalized gap \(\Delta_n(Q_i)/(K_i \abs{z(Q_i)})\) converges in the ordered limit to \(4 S_X\). Moreover, there exists an open sub-window \(w \in (0, \rho]\) (independent of \(C, \beta, \eta\)) on which \(611.688 < g(X) < 612.266\) and \(6357.8 < 4 S_X g(X) < 6362.8\); for each fixed \(C \ge 0\), \(\beta > 0\), and \(\eta \in (0, 1)\), there exist \(A, \delta > 0\) such that every input with \(K > 0\), \(X \in W_w\), \(\kappa = 0\), \(0 < \lambda < \delta\), \(\abs{h_\Pi} \ge \beta(K\lambda)^3\), and \(\abs{J} \le C K \lambda\) satisfies both the chiral phase~\eqref{eq:magnetic-mass} and \(6357.8 < K^2 \Delta_n(Q)/\abs{h_\Pi} < 6362.8\) for all sufficiently large \(n\).
  \item \emph{Enlarged Heisenberg exchange and variable-exponent boundary.} For \(\kappa = 0\) and any fixed \(a \in (3/4, 1]\), \(C \ge 0\), \(\beta > 0\), and \(\eta \in (0, 4 a - 3)\), there exist \(A, \delta > 0\) such that every input with \(K > 0\), \(X \in W_\rho\), \(\kappa = 0\), \(0 < \lambda < \delta\), \(\abs{h_\Pi} \ge \beta(K\lambda)^3\), and \(\abs{J} \le C K \lambda^a\) realizes the chiral phase~\eqref{eq:magnetic-mass} with relative error \(A \lambda^{4 a - 3 - \eta}\). More sharply, there exists a single nondecreasing function \(\varepsilon : (0, \infty) \to (0, 1]\) with \(\varepsilon(q) \downarrow 0\) as \(q \downarrow 0\) such that \(B(q) = q^{4 - \varepsilon(q)}\) satisfies \(q^4 / B(q) \to 0\) and \(B(q)/q^r \to 0\) for every fixed \(r < 4\), and: (a)~for all sufficiently small \(q > 0\) and every \(Q\) with \(K > 0\), \(X \in W_\rho\), and perturbation scale \(q\), the contrast obeys \(\abs{D_n(Q) - 4 K S_X z(Q)} \le \varepsilon(q) K B(q)\) eventually in \(n\), and whenever \(\abs{z(Q)} \ge B(q)\) (or \(\abs{D_n(Q)} \ge K B(q)\) infinitely often), \(Q\) satisfies the chiral phase and relative gap estimate with error \(\varepsilon(q)\) (realizing both chiralities along explicit families with \(\kappa < 0\), \(J = t > 0\), and also with three distinct exchanges, nonzero \(J\), and \(\kappa > 0\)); and (b)~for every fixed \(\beta > 0\), all sufficiently small \(\lambda > 0\), and every \(Q\) with \(K > 0\), \(X \in W_\rho\), \(\kappa = 0\), \(\abs{h_\Pi} \ge \beta(K\lambda)^3\), and \(\abs{J} \le K x^{1 + \varepsilon(x)}\) where \(x = \lambda^{3/4}\), \(Q\) realizes the magnetic chiral phase with relative error \(\varepsilon(x)\).
  \item \emph{Compact direction uniformity and spatially stopped paths.} For every compact subset \(S \subset \R^3\) disjoint from the three coordinate planes (\(v_x v_y v_z \ne 0\) on \(S\)) and any fixed \(C \ge 0\), \(\eta \in (0, 1)\), there exist \(A, \delta > 0\) such that every input \(Q\) with \(K > 0\), \(X \in W_\rho\), \(\kappa = 0\), \(\mathbf h = t v\) for some \(v \in S\) and \(t \ne 0\), \(\abs{J} \le C K \lambda\), and \(\lambda < \delta\) satisfies the chiral phase~\eqref{eq:magnetic-mass}, \(\limsup_{n \to \infty} \abs{\Delta_n(Q)/\cM_{\mathrm{mag}}(Q) - 1} \le A \lambda^{1-\eta}\), and uniform three-state band, gap, locality, and transported-string estimates along every spatially stopped profile \(u \mapsto \min(s_p, u)\) (\(u \in [0, 1]\)) with constants independent of both the admissible profile \(s\) and the stopping value \(u\).
  \item \emph{Improved infinite-plane gap and static structure-factor sum rule.} For any coupling tuple in the chiral phase, set \(D_* = \limsup_{n \to \infty} \Delta_n(Q)\). Then \(D_* \ge \max\{\cM/2, (1 - e)\cM\}\), the infinite-plane GNS generator has spectral gap at least \(D_*\) above \(\Omega\), and for any two local spin polynomials \(X, Y\), the finite-volume connected Fourier sums \(\sum_{p \in \{-L/2, \dots, L/2 - 1\}^2} \langle X; \tau_p Y \rangle_R \, \ee^{\ii k \cdot p}\) (with no \(L^{-2}\) factor) converge uniformly in momentum \(k \in \mathbb T^2\), base cell, and band state to a continuous static structure factor \(S_{X, Y}(k)\) obeying
  \begin{equation}\label{eq:ssf-sum-rule}
    0 \le S_{X^\dagger, X}(k), \qquad
    D_* S_{X^\dagger, X}(k) \le S_{X^\dagger, \partial_Q X}(k)
    \qquad \forall k \in \mathbb T^2.
  \end{equation}
  \item \emph{Isospectral opposite-chirality mirror pairs.} For every \(L \ge 2\), reversing the signs of \(h_y\) and \(\kappa\) transposes the matrix \(H_L(Q)\) and preserves the entire spectrum with all multiplicities. In particular, for \(X \in W_\rho\) (\(\max_a X_a = 1\)), \(J = t > 0\), \(\kappa = 0\), and sufficiently small \(t > 0\), the fields \((t, t, t)\) and \((t, -t, t)\) have identical full spectra at every side \(L \ge 2\) yet opposite bulk Chern numbers \(+1\) and \(-1\). Under the pure magnetic hypotheses of Theorem~\ref{thm:main}(2) (for any fixed \(C \ge 0\), \(\beta > 0\), and sufficiently small \(\lambda > 0\)), adding the same positive three-spin bias \(+27 K q^3\) to both Hamiltonians resolves the sign through the fourth-gap difference \(\Delta_n(Q^{(+27)}) - \Delta_n(\widetilde Q^{(+27)})\) having the sign of \(h_\Pi\) for all sufficiently large \(n\).
\end{enumerate}
\end{theorem}

\begin{remark}[Order of quantifiers and scope boundaries]\label{rem:scope}
The order of quantifiers is essential throughout Theorems~\ref{thm:main} and~\ref{thm:extended}. First, the exchange window \(\rho \in (0, 1/80]\) and cubic coefficient \(g\) are fixed once and for all. Next, the angular, exchange, and relative-error parameters \((C, \beta, \eta)\) or \((c, r, \tau)\) fix the error prefactor \(A\) and weak-coupling cutoff \(\delta\). Only then is a coupling tuple \(Q\) fixed, after which the finite-volume decay constants \(C', a'\) and the even-torus threshold \(L_0\) are chosen; no relation between \(L\) and the weak couplings is ever imposed. Conversely, the theorem makes no claim about practical lower bounds on \(\rho\) or \(\delta\), convergence (as opposed to an eventual two-sided bound) of \(\Delta_n(Q)\) at fixed nonzero coupling, coordinate planes \(h_\Pi = 0\) at \(\kappa = 0\), quartic or stronger cancellations \(\abs{z} = O(q^4)\), odd torus periods, quantized thermal Hall conductance, or physical braiding of pinned vortices.
\end{remark}

%% file: reference.tex
\section{Chiral Reference Band without Static Gauge}\label{sec:reference}

Before treating the magnetic field and Heisenberg exchange, we analyze the microscopic spin Hamiltonian~\eqref{eq:spinH} in the pure-chirality reference sector \(J = 0\), \(\mathbf h = \mathbf 0\), \(\kappa \ne 0\) and establish the exact non-conservation of plaquette fluxes once \(\mathbf h\) is turned on.

\subsection{Loss of plaquette conservation}\label{subsec:ref-flux}

For each unit cell \(r \in \Lambda_L\), let \(W_r\) denote the six-spin hexagonal plaquette operator encircling the hexagon based at \(A_r\), carrying the outward Pauli component at each of its six vertices:
\begin{equation}\label{eq:W-hex}
  W_r
  = \sigma_{A_r}^z \, \sigma_{B_{r + e_1}}^y \, \sigma_{A_{r + e_1}}^x \,
    \sigma_{B_{r + e_1 + e_2}}^z \, \sigma_{A_{r + e_2}}^y \, \sigma_{B_{r + e_2}}^x.
\end{equation}
Working directly in the physical spin algebra without projecting onto aligned dimers, each \(W_r\) is Hermitian and involutory (\(W_r^2 = \Id\)), all \(W_r\) mutually commute, and their product over the torus equals \(\Id\).

\begin{proposition}[Flux non-conservation]\label{prop:flux-break}
Let \(L \ge 2\). For any couplings \(Q = (K, J, \mathbf h, \kappa)\) with \(h_x h_y h_z \ne 0\) and every unit cell \(p \in \Lambda_L\), the plaquette operator \(W_p\) fails to commute with the microscopic Hamiltonian: \([H_L(Q), W_p] \ne 0\).
\end{proposition}

\begin{proof}[Proof outline]
For \(L \ge 2\), the six vertices of hexagon \(p\) are distinct sites. Every Kitaev bond term and every three-spin term \(T_{i, a}\) commutes with \(W_p\), whereas each single-site field term \(-h_a \sigma_i^a\) at a vertex of hexagon \(p\) whose outward Pauli component differs from \(a\) anticommutes with \(W_p\). Expanding \([H_L(Q), W_p]\) in the Pauli-word basis (orthonormal with respect to the normalized Hilbert--Schmidt inner product \(2^{-2L^2}\Tr(A^\dagger B)\)) isolates linearly independent six-spin words carrying coefficients proportional to \(h_a\), so commutation forces \(\mathbf h = \mathbf 0\), contradicting \(h_x h_y h_z \ne 0\).
\end{proof}

Proposition~\ref{prop:flux-break} confirms that the endpoint Hamiltonian \(H_L(Q)\) mixes flux sectors globally; every subsequent argument must operate on the full \(2^{2 L^2}\)-dimensional Hilbert space.

\subsection{Flux-free ground selection on even tori}\label{subsec:ref-parity}

Consider now the solvable reference Hamiltonian
\begin{equation}\label{eq:exactH}
  H_{\mathrm{ref}}(x, y, \kappa)
  = H_L\bigl((x, y, 1), 0, \mathbf 0, \kappa\bigr),
  \qquad x, y \in [4/5, 6/5], \quad 0 < \abs{\kappa} \le \kappa_{\max},
\end{equation}
measured in units of the \(z\)-bond exchange, where \(\kappa_{\max} = (84 \cdot 2^{480})^{-1}\) is an explicit small-chirality cap. Because \([H_{\mathrm{ref}}, W_r] = 0\) for all \(r \in \Lambda_L\), \(\cH_L\) decomposes into joint eigenspaces of the plaquette operators \(W_r = \pm 1\) together with two non-contractible loop operators winding around the \(e_1\) and \(e_2\) cycles of the torus. On each joint eigenspace, dressed bond products construct odd Clifford operators realizing a quadratic Majorana Hamiltonian whose single-particle spectrum is governed by a \(2 L^2 \times 2 L^2\) purely imaginary, Hermitian, skew-symmetric hopping matrix (\(M^\dagger = M\), \(M^{\mathsf T} = -M\)) depending on the signed flux configuration and boundary holonomy.

To separate the zero-flux sector from all states carrying at least one frustrated plaquette (\(W_r = -1\)) without fixing a static gauge or appealing externally to reflection positivity~\cite{lieb1994}, we use a phase-averaged log-determinant bound. Expressing the sum of singular values of the zero-mass sublattice hopping block through \(\Tr\abs{M_{\mathrm{sub}}} = \frac{1}{\pi}\int_0^\infty \log\det(\Id + t^{-2} M_{\mathrm{sub}}^\dagger M_{\mathrm{sub}})\dd t\), comparing circular phase averages via trace majorization and supporting-hyperplane inequalities for positive determinants, and incorporating an explicit small-\(\kappa\) perturbation bound shows that for \(\abs{\kappa} \le \kappa_{\max}\) and all \(L \ge 2^{246}\), every flux configuration with \(F \ge 1\) negative plaquettes incurs a uniform energy penalty of at least \(F / 400000\) (entering the full spin operator inequality alongside a vanishing finite-volume remainder).

Inside the zero-flux sector (\(W_r = +1\) for all \(r\)), there are four choices of boundary-condition twists \((\epsilon_1, \epsilon_2) \in \{+1, -1\}^2\) corresponding to periodic (\(+1\)) and antiperiodic (\(-1\)) Majorana phases around the two cycles of the torus. Crucially, the physical spin Hilbert space enforces a global fermion-parity constraint linking the Majorana occupation parity to the boundary twists; the explicit dependence of physical fermion parity on the gauge configuration, boundary conditions, and determinant of the Majorana basis transformation was derived by Pedrocchi, Chesi, and Loss~\cite{pedrocchi2011}. On an \emph{even} \(L \times L\) torus, tracking a corrected occupation count along a continuous path that preserves discrete spectrum and rank while reversing a single mode in the periodic sector reveals a sharp asymmetry across the four sectors:
\begin{itemize}
  \item In the three \emph{nonperiodic} sectors \((\epsilon_1, \epsilon_2) \in \{(+1, -1), (-1, +1), (-1, -1)\}\), the Majorana Fock vacuum has physical parity and survives inside \(\cH_L\). Because \(\kappa \ne 0\) makes the positive Bloch eigenvalue \(\Delta_{x,y,\kappa}(z, w) = \sqrt{\abs{f_{x,y}(z, w)}^2 + (2\kappa S(z, w))^2}\) strictly positive everywhere on the Brillouin torus \(\mathbb T^2\), all three nonperiodic vacua are uniformly gapped and their ground-state energies agree up to an exponentially small toroidal splitting.
  \item In the \emph{periodic} sector \((\epsilon_1, \epsilon_2) = (+1, +1)\), the bare Majorana vacuum has \emph{unphysical} parity whenever \(\kappa \ne 0\) and is projected out of \(\cH_L\). Writing \(S_{x,y} := S_{(x,y,1)}\), restoring physical parity requires occupying at least one bulk Majorana quasiparticle mode, placing the lowest physical eigenstate in the periodic sector at excitation energy near the bulk single-particle gap
  \begin{equation}\label{eq:bulk-gap-ref}
    \Delta_{\mathrm{bulk}}(x, y, \kappa)
    = 2 \min_{(z, w) \in \mathbb T^2} \Delta_{x,y,\kappa}(z, w)
    = 4 \abs{\kappa} S_{x,y} - O(\abs{\kappa}^3),
  \end{equation}
  explicitly bounded by \(0 \le 4\abs{\kappa} S_{x,y} - \Delta_{\mathrm{bulk}}(x, y, \kappa) \le 134832\abs{\kappa}^3\) for \(x, y \in [4/5, 6/5]\).
\end{itemize}
The exclusion of the fully periodic candidate vacuum and the resulting threefold torus degeneracy in the gapped non-Abelian phase were previously identified by Kells, Slingerland, and Vala~\cite{kells2009}; we establish quantitative finite-volume estimates for the splitting and fourth-level gap in the present normalization.

\begin{proposition}[Reference three-state band]\label{prop:ref-band}
For \(x, y \in [4/5, 6/5]\) and \(0 < \abs{\kappa} \le \kappa_{\max}\), there exist \(a_0(x, y, \kappa) > 0\) and an even-size threshold \(L_*(x, y, \kappa) \ge 2^{246}\) such that on every even torus \(L \ge L_*\):
\begin{enumerate}
  \item The lowest three eigenvalues of \(H_{\mathrm{ref}}(x, y, \kappa)\) lie inside the zero-flux subspace and split by at most \(32 L^2 \ee^{-a_0 L}\).
  \item Constructing an explicit one-quasiparticle eigenstate in the periodic zero-flux sector yields an upper bound on \(E_4(H_{\mathrm{ref}})\) which, combined with the independent lower bound above the three-state band, gives
  \begin{equation}\label{eq:ref-fourth-rate}
    \abs{\bigl(E_4(H_{\mathrm{ref}}) - E_3(H_{\mathrm{ref}})\bigr) - \Delta_{\mathrm{bulk}}(x, y, \kappa)}
    \le \frac{C_{\mathrm{ref}}(x, y, \kappa)}{L},
  \end{equation}
  so \(E_4(H_{\mathrm{ref}}) - E_3(H_{\mathrm{ref}}) \to \Delta_{\mathrm{bulk}}(x, y, \kappa)\) as \(L \to \infty\) along even sizes.
  \item The rank-\(3\) ground-state projector \(P_0\) obeys exponential local indistinguishability on every cell ball of radius \(\lfloor L/32 \rfloor\).
\end{enumerate}
\end{proposition}

\begin{remark}[Contrast with the strongly anisotropic Abelian phase]\label{rem:contrast-abelian}
In the strongly anisotropic \(z\)-dominant regime \(\abs{K_x} + \abs{K_y} < K_z\) with \(K_x K_y \ne 0\) (excluding the degenerate boundary \(K_x K_y = 0\), comprising decoupled one-dimensional chains when only one of \(K_x, K_y\) vanishes and the isolated-dimer limit \(K_x = K_y = 0\) where the ground degeneracy is \(2^{L^2}\)), all four zero-flux boundary sectors carry physical parity in their Fock vacua, yielding a four-state toric-code ground band separated from the fifth level by the two-vison plaquette gap \(O(K_x^2 K_y^2 / K_z^3)\)~\cite{kitaev2006,vidal2008,kells2008,lee2017}. Around isotropy with \(\kappa \ne 0\), the parity inversion of the periodic Majorana vacuum removes one ground state and produces the three-dimensional topological ground band of the chiral spin-liquid phase on the torus (which carries the three-dimensional Ising fusion representation after basis change in each torus direction), with the fourth-level gap given to leading order by the bulk Majorana gap \(4 K_z S_X \abs{\kappa/K_z}\) rather than by the vison gap.
\end{remark}

%% file: star.tex
\section{Exact Third-Order Magnetic Mass}\label{sec:star}

We now show how a weak uniform magnetic field opens a third-order chiral mass with a positive cubic response coefficient in the full spin algebra, how the exact flipped-bond resolvent determines the isotropic enclosure \(g(1, 1, 1) \in [611.78, 612.26]\), and how local Dirac-node response extends \(g(X)\) with Lipschitz control to an open neighborhood \(W_\rho\).

\subsection{Plaquette selection rules at a vertex star}\label{subsec:star-selection}

Decompose each component of the uniform magnetic field by grouping its two endpoint spins across every bond of type \(a \in \{0, 1, 2\}\):
\begin{equation}\label{eq:edge-field}
  \sum_{i} \sigma_i^a
  = \sum_{r \in \Lambda_L} \bigl(\sigma_{A_r}^a + \sigma_{B_{r + \delta_a}}^a\bigr)
  =: \sum_{r \in \Lambda_L} \Sigma_r^a.
\end{equation}
Acting on the zero-flux subspace \(P_{\mathrm{flat}}\) of the unperturbed massless Kitaev Hamiltonian \(H_0 = H_L(K, 0, \mathbf 0, 0)\), the two Pauli operators \(\sigma_{A_r}^a\) and \(\sigma_{B_{r + \delta_a}}^a\) anticommute with the exact same pair of hexagonal plaquette operators adjacent to bond \((r, a)\) and commute with all other plaquettes~\cite{baskaran2007,knolle2015}. Let \(R_0\) be a reduced resolvent of \(H_0\) at a reference energy \(e\) orthogonal to the \emph{entire} zero-flux subspace (\(R_0 P_{\mathrm{flat}} = P_{\mathrm{flat}} R_0 = 0\), \((H_0 - e) R_0 = \Id - P_{\mathrm{flat}}\), commuting with every plaquette \(W_p\); in the isotropic coefficient computation below, \(e = -\Tr\abs{M_{\mathrm{sub}}}\) is the periodic zero-flux vacuum energy). For any torus side \(L > 2\) (at \(L = 2\), distinct parallel bonds can share the same plaquette pair), the \(\Z_2\) plaquette-charge grading enforces exact selection rules:
\begin{itemize}
  \item First-order field insertions change two plaquettes and vanish identically when projected onto \(P_{\mathrm{flat}}\).
  \item Second-order insertions \(P_{\mathrm{flat}} \Sigma_r^a R_0 \Sigma_s^b P_{\mathrm{flat}}\) vanish unless \(a = b\) and \(r = s\), collapsing strictly onto single bonds (their Dirac-node projections shift only the effective bond exchanges \((K_x, K_y, K_z)\) without opening a gap).
  \item Third-order insertions \(P_{\mathrm{flat}} \Sigma_r^a R_0 \Sigma_s^b R_0 \Sigma_t^c P_{\mathrm{flat}}\) with distinct axes \(a, b, c\) vanish unless the three bonds \((r, a), (s, b), (t, c)\) meet at a common lattice site \(i\), forming a vertex star. Thus the exact third-order effective magnetic interaction collapses to a sum over vertex stars containing all eight endpoint assignments of \((\sigma_i^a + \sigma_{n_a(i)}^a)(\sigma_i^b + \sigma_{n_b(i)}^b)(\sigma_i^c + \sigma_{n_c(i)}^c)\) separated by the \emph{exact} intermediate flipped-bond resolvents.
\end{itemize}
Similarly, every Heisenberg term transverse to the Kitaev bond axis, \(J \sigma_{A_r}^b \sigma_{B_{r+\delta_a}}^b\) (\(b \ne a\)), flips four plaquettes around bond \((r, a)\), while the diagonal term \(J \sigma_{A_r}^a \sigma_{B_{r+\delta_a}}^a\) shifts \(K_a \mapsto K_a - J\) (explaining why the natural reference unit is \(K_z - J\)). In combination with the magnetic field, these transverse Heisenberg components generate time-reversal-even corrections (including third-order terms proportional to \(J h_a^2\)) that are distinct from the chiral mass and are handled separately in the normal form of Section~\ref{sec:gap}.

\subsection{Single-bond flip energy via rational quadrature}\label{subsec:star-quadrature}

Evaluating the exact third-order star resolvent at the isotropic point \((K_x, K_y, K_z) = (1, 1, 1)\) requires a rigorous positive lower bound on the energy cost of reversing a single bond sign in the periodic zero-flux \(L^2 \times L^2\) sublattice hopping block \(M_{\mathrm{sub}}\). Changing the sign of one bond perturbs \(M_{\mathrm{sub}}\) by a rank-\(1\) update (corresponding to a rank-\(2\) update of the \(2 L^2 \times 2 L^2\) Hermitian Majorana matrix), altering \(M_{\mathrm{sub}}^\dagger M_{\mathrm{sub}}\) so that its determinant ratio at imaginary frequency \(\omega > 0\) reduces to a scalar rational function of the rescaled local Green's function \(U_L(\omega^2) = \omega^2 G_{ii}(\omega^2)\). The thermodynamic-limit energy cost of an adjacent vison pair in the isotropic Kitaev model has also been evaluated via the scattering phase shift of a single bond reversal by Panigrahi, Coleman, and Tsvelik~\cite{panigrahi2023}; our application requires a rigorous lower bound uniform in finite volume and quantitative control of the associated many-body resolvents.

To bound the resulting singular-value energy gain without floating-point approximation, we compute combinatorial return-walk moments of the honeycomb hopping operator and construct a degree-\(14\) rational quadrature scheme (with \(14\) lower rational bracketing endpoints for the degree-\(14\) denominator polynomial and \(29\) upper endpoints for the companion numerator polynomial, verified purely by exact integer arithmetic). This yields a size-uniform lower bound on the single-bond flip energy gain in singular-value units:
\begin{equation}\label{eq:one-flip}
  \Tr\abs{M_{\mathrm{sub}}} - \Tr\abs{M_{\mathrm{sub}}^{\mathrm{flip}}} \ge \frac{21904}{100000} = 0.21904
  \qquad (L \ge 29).
\end{equation}
Lifting this estimate to the physical spin Hilbert space on large even periodic flat-gauge tori guarantees well-posedness and quantitative bounds for the exact intermediate resolvents entering the third-order star operator.

\subsection{Isotropic enclosure from threefold star symmetry}\label{subsec:star-spoke}

A direct matrix inversion of the third-order star on the infinite plane would face a growing many-body Hilbert space. Instead, we project the exact star resolvent equations and their adjoints onto cyclic Krylov--Jacobi chains built from \(62\) integer-certified odd vacuum moment intervals (verified to tolerance \(10^{-46}\) at denominator \(10^{120}\) on sufficiently large periodic tori and reduced to \(14\)-row tridiagonal chains with explicit truncation bounds at denominator \(10^{32}\)).

A key structural simplification emerges from the \(C_3\) symmetry around each isotropic vertex star. Decompose the three bond wave packets meeting at a vertex into a symmetric \emph{common} radial channel (identical along all three bond directions) and three \emph{transverse} packets (spanning two independent transverse directions) whose sum across the three bond directions vanishes identically:
\begin{equation}\label{eq:spoke-sum-zero}
  \psi_x^{\perp} + \psi_y^{\perp} + \psi_z^{\perp} = 0.
\end{equation}
Constructing the subspace annihilated by the orthogonal transverse mode associated with a pair of distinct bond directions \(a \ne b\) and verifying its invariance under the exact resolvents shows that projecting cross-direction contractions multiplies every transverse creation operator by the exact factor \(-1/2\) while leaving every symmetric-mode creation operator unchanged (factor \(+1\)). Consequently, a product carrying \(n\) transverse operators picks up the exact geometric factor \((-1/2)^n\) across distinct bond directions (verified with exact integer divisibility checks), reducing all cross-direction contractions to explicit integer evaluations along a single bond direction.

Testing the primary and adjoint star equations against four finite sparse integer trial vectors (storing exact integer residuals and bounding the orthogonal remainder via the vacuum seminorm and weighted Gram form alongside operator-norm remainder bounds on the relevant supports) yields a rigorous two-sided enclosure at the isotropic point:
\begin{equation}\label{eq:iso-g-proof}
  611.78 \le g(1, 1, 1) \le 612.26.
\end{equation}
Combining~\eqref{eq:iso-g-proof} with the exact isotropic Dirac chirality factor \(4 S_{(1,1,1)} = 6\sqrt{3}\) gives
\begin{equation}\label{eq:iso-slope-proof}
  6357.8 < 6\sqrt{3}\, g(1, 1, 1) < 6362.8.
\end{equation}
Note that Kitaev~\cite{kitaev2006} first expressed the third-order effective Hamiltonian in terms of the projected Green functions and then used a qualitative approximation in which intermediate excitation energies were taken to be of order the Kitaev exchange, distinguishing two classes of three-spin configurations and retaining the quadratic Majorana contribution for the single-particle spectrum. Here we retain all eight endpoint assignments and evaluate the intermediate flipped-bond resolvents without a constant-denominator approximation, which shifts the quantitative prefactor substantially while preserving the exact cubic scaling \(\propto \abs{h_x h_y h_z}/K^2\).

\subsection{Anisotropic continuation with axis symmetry}\label{subsec:star-lip}

To extend \(g\) away from \((1, 1, 1)\) to an open exchange neighborhood \(W_\rho\), we define a time-filtered local response \(g_0(x, y)\) evaluated at the Dirac zeros \((z_X, w_X)\) of \(f_X(z, w) = 1 + x z + y w\) and match \(g_0(1, 1) = g(1, 1, 1)\) directly with the isotropic periodic-vacuum calculation. Combining low-energy shell counting, momentum-averaged covariance estimates, and the zero-mass limit establishes uniform Lipschitz regularity of \(g_0\) on \([4/5, 6/5]^2\) with no singular division by the vanishing Dirac energy, yielding
\begin{equation}\label{eq:lip-g0}
  \abs{g_0(x, y) - g_0(x', y')} \le L_{\mathrm{mass}} \bigl(\abs{x - x'} + \abs{y - y'}\bigr)
\end{equation}
and matching \(g_0(1, 1) = g(1, 1, 1)\). Defining the exchange-normalized cubic response coefficient by \(g(X) = g_0(X_x/X_z, X_y/X_z)/X_z^2\) produces an explicit open radius \(\rho \in (0, 1/80]\) such that for all \(X, Y \in W_\rho\),
\begin{equation}\label{eq:window-g}
  610.78 \le g(X) X_z^2 \le 613.26, \qquad
  g(X) > 0, \qquad
  \abs{g(X) - g(Y)} \le D_{\mathrm{lip}} \dist(X, Y).
\end{equation}

Although the definition \(g(X) = g_0(X_x/X_z, X_y/X_z)/X_z^2\) singles out the \(z\) axis as a reference coordinate, full \(S_3\) symmetry follows cleanly once the weak-field gap asymptotic (Theorem~\ref{thm:main}(2)) is established, without needing a gauge-invariant resolvent formula. For every axis permutation \(\pi \in S_3\), simultaneously permuting both the Kitaev couplings and the magnetic field preserves the entire microscopic spectrum with multiplicity at every \(L \ge 2\):
\begin{equation}\label{eq:perm-levels}
  \mathrm{Spec}\bigl(H_L(K \circ \pi, J, \mathbf h \circ \pi, \kappa)\bigr)
  = \mathrm{Spec}\bigl(H_L(K, J, \mathbf h, \kappa)\bigr),
\end{equation}
proved by unitary site-and-spin relabeling (composed with mirror transposition when \(\pi\) is odd). Because the diagonal field \(\mathbf h = (t, t, t)\) is invariant under every \(\pi \in S_3\), comparing the physical ordered weak-field limit of the fourth gap for \(X\) and \(X \circ \pi\) alongside Heron's symmetric formula for \(S_X^2\) immediately proves
\begin{equation}\label{eq:axis-symm}
  S_{X \circ \pi} = S_X, \qquad g(X \circ \pi) = g(X)
  \qquad \forall \pi \in S_3,\; X \in W_\rho \text{ with } \max_a X_a = 1.
\end{equation}
By continuity of \(4 S_X g(X)\) at \(X = (1, 1, 1)\) and~\eqref{eq:iso-slope-proof}, shrinking \(\rho\) to a smaller uniform open window \(w \in (0, \rho]\) ensures \(611.688 < g(X) < 612.266\) and \(6357.8 < 4 S_X g(X) < 6362.8\) throughout \(W_w\), independent of all field-direction and exchange parameters.

%% file: gap.tex
\section{Uniform Spectral Gap under Spatial Modulation}\label{sec:gap}

The central analytic challenge of Theorem~\ref{thm:main} is to prove a volume-independent spectral gap \(E_4 - E_3 = \cM \bigl(1 + O(\abs{z}^\tau)\bigr)\) on arbitrarily large even tori \(L\) without imposing any coupling-dependent upper bound on \(L\), and to maintain a uniform lower bound \(\ge \cM/2\) simultaneously along all slowly varying spatial profiles \(s : \Lambda_L \to [0, 1]\).

\subsection{Filtered Schrieffer--Wolff normal form}\label{subsec:gap-normal}

For each unit cell \(p \in \Lambda_L\), write \(h_p(K, J, \mathbf h, \kappa)\) for the cell-centered microscopic interaction summand so that \(H_L(Q) = \sum_{p \in \Lambda_L} h_p(K, J, \mathbf h, \kappa)\). Absorbing the second-order Dirac-node exchange shift \(B \in \R^3\) and the calibrated third-order chiral mass \(m\) (with \(m\) matching the sign of \(z(Q)\)) into the rescaled reference Hamiltonian \(R_p = (K_z - J) h_p((x, y, 1), 0, \mathbf 0, m)\), define the first-order flux-mixing perturbation \(V_p = h_p((J, J, J), J, \mathbf h, 0)\) (consisting of the magnetic field and the Heisenberg components transverse to the Kitaev bond axis) and the second-order exchange counterterm \(C_p^{(2)} = (K_z - J) h_p(B, 0, \mathbf 0, 0)\). For any cell profile \(s : \Lambda_L \to [0, 1]\), form the spatially modulated cubic-polynomial Hamiltonian
\begin{equation}\label{eq:rampH}
  \mathcal H_L[s]
  = \sum_{p \in \Lambda_L} \Bigl(
      R_p + s_p V_p + s_p^2 C_p^{(2)} + s_p^3 \bigl(h_p(Q) - R_p - V_p - C_p^{(2)}\bigr)
    \Bigr).
\end{equation}
At \(s \equiv 0\), \(\mathcal H_L[0] = (K_z - J) H_{\mathrm{ref}}(x, y, m)\) is the gapped three-state reference model of Section~\ref{sec:reference}; at \(s \equiv 1\), \(\mathcal H_L[1] = H_L(Q)\) is the exact physical spin Hamiltonian.

A spatial profile \(s : \Lambda_L \to [0, 1]\) is called \emph{slowly varying} if
\begin{equation}\label{eq:slow-def}
  0 \le s_p \le 1, \qquad
  L \abs{s_p - s_{p'}} \le 64 \, d(p, p')
  \qquad \forall p, p' \in \Lambda_L.
\end{equation}
Constructing a filtered local Schrieffer--Wolff conjugation~\cite{sw1966,datta1996,bdl2011} through third order brings the modulated Hamiltonian into a normal form consisting of the reference operator \(H_{\mathrm{ref}}\), localized high-energy terms that annihilate low-energy eigenstates, a cell-localized intermediate remainder of strength \(O(K q^2)\) (containing both time-reversal-even corrections such as \(J h_a^2\) and remaining time-reversal-odd cubic terms proportional to \(h_\Pi\)), and an \(O(K q^4)\) tail per unit cell (together with spatial gradient terms controlled by~\eqref{eq:slow-def}). Crucially, the \(O(K q^4)\) tail dictates the exponent boundary \(r < 4\) in Theorem~\ref{thm:main}(3) and \(a > 3/4\) in Theorem~\ref{thm:extended}(2) guaranteed by the fourth-order remainder estimate (Figure~\ref{fig:scaling}(a)): whenever \(\abs{z(Q)} \ge c q^r\) with \(r < 4\), the ratio \(q^4 / \abs{z(Q)} \le c^{-1} q^{4 - r}\) vanishes as \(q \downarrow 0\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.20,5.85);

  \begin{scope}[shift={(1.10,0.95)},x=6.4545cm,y=11.6667cm]
    \fill[chiralfill]
      (0,0) -- (0,{1/3})
      -- plot[domain=0:1.0,samples=60] ({\x},{4/(3+\x) - 1})
      -- (1.0,0) -- cycle;

    \draw[chiralink,densely dashed,line width=1.15pt]
      plot[domain=0:1.0,samples=60] ({\x},{4/(3+\x) - 1});

    \draw[vermilion,line width=1.55pt] (0,0) -- (0,{1/3});

    \draw[vermilion,fill=white,line width=0.95pt] (0,{1/3}) circle (2.2pt);
    \draw[vermilion,fill=white,line width=0.95pt] (0,0) circle (2.2pt);
    \draw[vermilion,fill=white,line width=0.95pt] (1.0,0) circle (2.2pt);

    \draw[midgray,densely dotted,line width=0.7pt] (0.75,0) -- (0.75,{1/15});
    \draw[chiralink,fill=white,line width=0.85pt] (0.75,{1/15}) circle (1.9pt);

    \node[font=\fontsize{6.8pt}{8.0pt}\selectfont\bfseries,text=chiralink,align=center]
      at (0.27,0.105) {Certified chiral phase\\[-1pt]\(\abs{z} \ge c q^r\), error \(A\abs{z}^\tau\)};

    \node[font=\fontsize{6.4pt}{7.6pt}\selectfont,text=chiralink,anchor=west]
      at (0.32,0.295) {\(\tau = \frac{4}{r} - 1 = \frac{4a - 3}{3}\)};
    \draw[chiralink,->,line width=0.55pt] (0.31,0.285) -- (0.24,0.238);

    \node[font=\fontsize{6.3pt}{7.4pt}\selectfont,text=vermilion,anchor=west,align=left]
      at (0.16,0.365) {Pure field (\(\kappa = 0,\, a = 1\))\\[-1pt]\(e = A\lambda^{1-\eta},\; \tau = (1-\eta)/3\)};
    \draw[vermilion,->,line width=0.55pt] (0.15,0.355) -- (0.025,0.315);

    \node[font=\fontsize{6.2pt}{7.3pt}\selectfont,text=vermilion,anchor=east,align=right]
      at (1.03,0.125) {Variable boundary\\[-1pt]\(q^{4-\varepsilon(q)}\), \(a \downarrow 3/4\)};
    \draw[vermilion,->,line width=0.55pt] (0.99,0.088) -- (1.00,0.015);

    \node[font=\fontsize{6.2pt}{7.2pt}\selectfont\itshape,text=subgray,align=center]
      at (0.82,0.285) {Unproved\\[-1pt](\(\tau \ge 4/r - 1\))};
  \end{scope}

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.20,5.85);

\foreach \rr/\rl in {3.0/3.0, 3.25/3.25, 3.5/3.5, 3.75/3.75, 4.0/4.0} {
  \pgfmathsetmacro{\tx}{1.10 + (\rr - 3.0)*6.4545}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\rl\)};
}
\node[font=\footnotesize] at (4.65,0.20) {Cancellation exponent \(r\) (\(\abs{z} \ge c q^r\))};

\foreach \rr/\al in {3.0/{1}, 3.3333/{9/10}, 3.75/{4/5}, 4.0/{3/4}} {
  \pgfmathsetmacro{\tx}{1.10 + (\rr - 3.0)*6.4545}
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
  \node[above=2pt,font=\scriptsize,text=subgray] at (\tx,5.85) {\(\al\)};
}
\node[font=\footnotesize,text=subgray] at (4.65,6.55) {Heisenberg exchange exponent \(a = 3/r\) (\(\abs{J}/K \le C \lambda^a\))};

\foreach \tt/\tl in {0/0, 0.1/0.1, 0.2/0.2, 0.3/0.3, 0.4/0.4} {
  \pgfmathsetmacro{\ty}{0.95 + \tt*11.6667}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.20,\ty) -- (8.07,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\tl\)};
}
\pgfmathsetmacro{\tythird}{0.95 + (1/3)*11.6667}
\draw[vermilion,line width=0.6pt] (1.10,\tythird) -- (1.23,\tythird);
\node[rotate=90,font=\footnotesize] at (0.34,3.40) {Relative-error exponent \(\tau\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.72,5.90) {(b)};

\begin{scope}[shift={(9.30,1.25)}]
  \draw[black,->,line width=0.65pt] (0.05,0.45) -- (5.45,0.45);
  \draw[black,->,line width=0.65pt] (2.80,0.20) -- (2.80,4.30);
  \node[anchor=west,font=\scriptsize] at (5.50,0.45) {\(\kappa\)};
  \node[anchor=east,font=\scriptsize] at (2.74,4.24) {\(\Delta_n(\kappa)\)};

  \fill[amberfill] (1.72,0.45) rectangle (2.18,4.00);
  \fill[amberfill] (3.42,0.45) rectangle (3.88,4.00);

  \draw[chiralink,line width=1.35pt] (0.30,2.3578) -- (1.95,0.45) -- (5.15,4.15);

  \draw[abelink,densely dashed,line width=1.15pt] (0.45,4.15) -- (3.65,0.45) -- (5.30,2.3578);

  \fill[vermilion] (2.80,1.4328) circle (2.3pt);
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=vermilion,align=left]
    at (2.88,3.25) {Isospectral\\[-1pt]at \(\kappa = 0\)};
  \draw[vermilion,->,line width=0.55pt] (3.08,2.94) -- (2.82,1.53);

  \draw[midgray,densely dotted,line width=0.7pt] (0.85,0.45) -- (0.85,1.7219);
  \draw[midgray,densely dotted,line width=0.7pt] (4.75,0.45) -- (4.75,3.6875);
  \fill[chiralink] (0.85,1.7219) circle (2.0pt);
  \fill[chiralink] (4.75,3.6875) circle (2.0pt);
  \draw[abelink,fill=white,line width=0.9pt] (4.75,1.7219) circle (2.0pt);

  \draw[vermilion,<->,line width=0.85pt] (4.86,1.77) -- (4.86,3.64);
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=vermilion,align=left]
    at (4.94,2.71) {\(\Delta^+{-\widetilde\Delta^+}\)\\[-1pt]\(> 0\)};

  \draw[black,line width=0.55pt] (0.85,0.45) -- (0.85,0.35);
  \draw[black,line width=0.55pt] (4.75,0.45) -- (4.75,0.35);
  \node[below=2pt,font=\fontsize{6.1pt}{7pt}\selectfont] at (0.85,0.35) {\(-27 K q^3\)};
  \node[below=2pt,font=\fontsize{6.1pt}{7pt}\selectfont] at (2.80,0.20) {\(0\)};
  \node[below=2pt,font=\fontsize{6.1pt}{7pt}\selectfont] at (4.75,0.35) {\(+27 K q^3\)};

  \draw[chiralink,line width=1.35pt] (0.50,4.58) -- (0.98,4.58);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (1.04,4.58) {\(h_\Pi > 0\)};
  \draw[abelink,densely dashed,line width=1.15pt] (3.10,4.58) -- (3.58,4.58);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (3.64,4.58) {\(h_\Pi < 0\)};

  \node[anchor=north,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=subgray]
    at (2.80,-0.22) {\(D_n = \frac{1}{2}(\Delta_n^+ - \Delta_n^-) = 4 K S_X z + O(K q^{4-\eta})\)};
\end{scope}
\end{tikzpicture}
\caption{Certified perturbation scaling exponents and differential fourth-gap spectroscopy. (a) Relative-error exponent region \(0 < \tau < 4/r - 1\) guaranteed by the fourth-order remainder estimate for mixed-mass cancellation \(\abs{z} \ge c q^r\) (\(r \in [3, 4)\), blue) and the dual Heisenberg exchange scaling \(\abs{J}/K \le C \lambda^a\) at \(\kappa = 0\) (top axis \(a = 3/r \in (3/4, 1]\), with relative error \(A\lambda^{4a-3-\eta} = A\lambda^{3\tau}\) for \(3\tau = 4a - 3 - \eta\)). The pure-field vertical segment \(r = 3\) (\(a = 1\), vermilion) reaches \(\tau \uparrow 1/3\) (error \(A\lambda^{1-\eta}\)), while the variable-exponent boundary \(B(q) = q^{4-\varepsilon(q)}\) (Theorem~\ref{thm:extended}(2), arrow approaching the excluded endpoint \((4, 0)\)) clears every fixed \(r < 4\) and \(a > 3/4\). Open circles mark boundary points excluded from the fixed-exponent region, and pure white marks unproved exponents \(\tau \ge 4/r - 1\). (b) Schematic fourth-gap profile \(\Delta_n(\kappa) \approx 4 K S_X \abs{\kappa/K + g(X)h_\Pi/K^3}\) versus three-spin coupling \(\kappa\) for an isospectral mirror pair (\(h_y \mapsto -h_y\)) with \(h_\Pi > 0\) (solid blue) and \(h_\Pi < 0\) (dashed purple). Although their full spectra coincide identically at \(\kappa = 0\) (vermilion dot, where they carry opposite Chern numbers \(\nu = \pm 1\) under the pure-magnetic hypotheses), evaluating fourth gaps at \(\kappa \pm 27 K q^3\) clears both leading-mass cancellation zones (pale amber bands around the two vertices, where no vanishing of the finite-volume gap is asserted and only the additive contrast bound holds at \(z = 0\)) and extracts \(4 K S_X z\) via \(D_n = \frac{1}{2}(\Delta_n^+ - \Delta_n^-)\), certifying the central chiral phase and sign \(\nu = \sgn(z)\) whenever the threshold \(\abs{D_n} \ge c K q^r\) (or \(\abs{z} \ge c q^r\)) holds; under the pure-magnetic hypotheses of Theorem~\ref{thm:main}(2), a single positive bias \(+27 K q^3\) already splits the mirror pair with the sign of \(h_\Pi\).}
\label{fig:scaling}
\end{figure}

\subsection{Volume-independent relative form bounds}\label{subsec:gap-relative}

To control an extensive sum \(\sum_{p \in \Lambda_L} T_p\) of localized Hermitian residuals without picking up a factor of \(L^2\), we split each \(T_p\) by an energy cutoff \(e_* \in (0, 1]\) relative to the reference Hamiltonian \(H_* = H_{\mathrm{ref}}(x, y, \kappa)\). The high-energy part of \(T_p\) annihilates all eigenstates of \(H_*\) with eigenvalue \(r \le E_1(H_*) + 2 e_*\). Comparing \(T_p\) against local flux-violation projectors and local Majorana occupation numbers inside a window centered at cell \(p\) (with exterior fluxes cleared by local Pauli rotations and local excitations transferred between doubled copies of the Hilbert space to handle zero modes without assuming a non-singular hopping matrix) proves a completely volume-independent operator-order inequality.

\begin{proposition}[Volume-independent relative form bound]\label{prop:low-relative}
For every fixed exponent parameter \(K_0 \in \Nat\) and all sufficiently large scale integers \(N\), if \(e_* \in (0, 1]\) satisfies \(N^{K_0} e_* \ge 1\), \(x, y \in [4/5, 6/5]\), and \(0 < \abs{\kappa} \le \kappa_{\max}\), then for all sufficiently large even \(L\) and every family \((T_p)_{p \in \Lambda_L}\) of Hermitian spin operators satisfying \(\norm{T_p} \le a\), the sixth-moment localization bound \(\norm{\mathcal E_{(p, A), s}(T_p)} (s + 1)^6 \le a (N^8 / e_*)^6\) for all \(s \in \Nat\) (where \(\mathcal E_{i, s}(T) = T - \mathbb E_{i, s}(T)\) is the remainder after averaging \(T\) over Pauli conjugations supported strictly outside radius \(s\) around site \(i\)), and \(T_p \Pi_{\le E_1(H_*) + 2 e_*} = 0\) (annihilating every eigenstate of \(H_*\) with eigenvalue at most \(E_1(H_*) + 2 e_*\), with no assumption of translation invariance or a perturbed path gap),
\begin{equation}\label{eq:low-relative}
  -\alpha (H_* - E_1(H_*)) \le \sum_{p \in \Lambda_L} T_p \le \alpha (H_* - E_1(H_*)),
  \qquad
  \alpha = 2 \cdot 10^{12} \, a \, N^{22} e_*^{-3}.
\end{equation}
\end{proposition}

Because the coefficient \(\alpha\) in~\eqref{eq:low-relative} is entirely independent of \(L\), any localized perturbation that annihilates the low-energy shell at or below \(E_1(H_*) + 2 e_*\) is controlled as a small relative form perturbation of \(H_* - E_1(H_*)\) uniformly in the thermodynamic limit, provided \(a N^{22} e_*^{-3} \ll 1\).

\subsection{Low-mode elimination along modulated paths}\label{subsec:gap-iteration}

It remains to eliminate the low-energy part of the conjugated normal-form perturbation acting inside the spectral shell at or below \(E_1(H_*) + 2 e_*\) so that Proposition~\ref{prop:low-relative} can absorb the remainder. On a finite torus, the active low-energy spectral subspace consists of the nonzero sector projections below the shell cutoff, drawn from the zero-flux boundary sectors and including multi-particle excitations whenever the cutoff lies above higher excitation thresholds. Matching the leading low-energy matrix elements across all active sectors simultaneously is achieved by averaging over exterior Pauli orbits and lifting four nodal wave-packet channels into a common local spin representative. At each elimination round at energy scale \(e'\), this lift matches the compressed matrix elements up to \(E_1(H_*) + 3 e'\), thereby annihilating low-energy eigenstates up to \(E_1(H_*) + 2 e'\) after filtering (aligned with the annihilation cutoff \(E_1(H_*) + 2 e_*\) of Proposition~\ref{prop:low-relative}) while controlling the induced action on the full low-energy spectral projection of each active sector.

Conjugating the modulated Hamiltonian \(\mathcal H_L[s]\) by a finite sequence of local unitaries built from these common lifts cancels the low-energy action step by step across a predetermined finite hierarchy of energy shells, chosen solely from the coupling scale \((q, \abs{z})\) before taking \(L\) large. After the final elimination round, starting from \(H_* + D\) (where \(D\) is a relatively bounded perturbation annihilating the low-energy subspace) and adding the remaining residual \(T\) along a fine mesh interpolates cleanly to the full conjugated operator without assuming a gap in advance: at each mesh step, operator-order comparison preserves the spectral gap above the three-state band and propagates the two-sided fourth-gap estimate all the way to the endpoint. Writing \(\Delta_{\mathrm{ref}}(Q) = (K_z - J)\,\Delta_{\mathrm{bulk}}(x_Q, y_Q, m_Q)\) for the physical-unit bulk gap of the calibrated reference operator \(\mathcal H_L[0] = (K_z - J) H_{\mathrm{ref}}(x_Q, y_Q, m_Q)\), we obtain:

\begin{proposition}[Uniform gap over all slowly varying spatial profiles]\label{prop:slow-gap}
For any fixed \(c > 0\), \(r \in [3, 4)\), and \(\tau \in (0, 4/r - 1)\), there exist \(A, \delta > 0\) such that whenever \(K > 0\), \(X \in W_\rho\), \(0 < q < \delta\), and \(\abs{z(Q)} \ge c q^r\), there is a single even-torus threshold \(L_0(Q)\) above which, for \emph{every} slowly varying profile \(s : \Lambda_L \to [0, 1]\) satisfying~\eqref{eq:slow-def},
\begin{equation}\label{eq:slow-gap-result}
  E_4(\mathcal H_L[s]) - E_3(\mathcal H_L[s]) \ge \frac{3}{4} \Delta_{\mathrm{ref}}(Q) > 0,
  \qquad
  \left\lvert \frac{E_4(\mathcal H_L[s]) - E_3(\mathcal H_L[s])}{\cM_{\mathrm{mix}}(Q)} - 1 \right\rvert
  \le A \abs{z(Q)}^\tau.
\end{equation}
\end{proposition}

Crucially, the torus threshold \(L_0(Q)\) depends only on the fixed couplings \(Q\) and never on the spatial profile \(s\). Taking \(s \equiv 1\) yields the endpoint fourth-gap asymptotic in Theorem~\ref{thm:main}(3); setting \(\kappa = 0\) and substituting \(q \le (C + 1)\lambda\) (or \(q \le (C + 1)\lambda^a\) with \(r = 3/a\) for \(a \in (3/4, 1]\)) yields Theorem~\ref{thm:main}(2) and the fractional exchange extension of Theorem~\ref{thm:extended}(2). Diagonalizing across a countable sequence of decreasing tolerances \(d_n \downarrow 0\) produces the single variable-exponent function \(\varepsilon(q) \downarrow 0\) of Theorem~\ref{thm:extended}(2) with no parameter ever chosen after the volume limit.

%% file: chiral.tex
\section{Emergent Majorana Algebra in the Spin Space}\label{sec:chiral}

Having established the uniform spectral gap along every slowly varying spatial modulation~\eqref{eq:slow-gap-result}, we now derive the exponential ground-state properties, construct continuous quasi-local unitary band transport, extract the bulk Chern number from transported microscopic spin strings, and realize the Ising fusion algebra on strip-localized spin operators.

\subsection{Exponential locality via two-stage spectral transport}\label{subsec:chiral-transport}

Standard exact spectral-flow constructions along uniformly gapped paths yield super-polynomial, and in suitable formulations almost-exponential, locality bounds~\cite{hastings2005,bmns2012}; exponential locality of the response to perturbations of bounded support has also been established using transformations of low-energy eigenvectors by De Roeck and Sch\"utz~\cite{deroeckschutz2015}. Exponential clustering follows from spectral-gap estimates under appropriate conditions on ground-sector matrix elements~\cite{hk2006,ns2006}. To obtain exponential local indistinguishability and clustering uniformly throughout the present three-state band, we exploit the additional freedom provided by Proposition~\ref{prop:slow-gap}: because the spectral gap holds uniformly for \emph{every} slowly varying cell profile \(s_p\) with Lipschitz modulus \(L\abs{s_p - s_{p'}} \le 64\,d(p, p')\), we can deform the Hamiltonian inside a localized spatial plateau surrounding any cell ball of radius \(\lfloor L/32 \rfloor\) while holding the complement fixed, executing a two-stage spectral transport from the reference band \(P_0\) to \(P_D\).

Combining Lieb--Robinson propagation bounds~\cite{ns2006,lr1972} with smoothed energy filters localized around the plateau (Gaussian-filter constructions provide related exponential locality estimates with controlled spectral errors~\cite{bachmann2026}) yields, with constants \(C', a' > 0\) determined solely by the fixed couplings \(Q\):
\begin{itemize}
  \item \emph{Exponential local indistinguishability:} for every operator \(O\) supported in a cell ball of radius \(\lfloor L/32 \rfloor\), \(\inf_{w \in \C}\norm{P_D O P_D - w P_D} \le C' \ee^{-a' L} \norm{O}\).
  \item \emph{Exponential three-state splitting:} evaluating the cell terms of \(H_L(Q)\) against the indistinguishability estimate compresses each local summand to a scalar on the band up to \(O(\ee^{-a' L})\), summing over \(L^2\) cells to give \(E_3(H_L) - E_1(H_L) \le C' K L^2 \ee^{-a' L}\).
  \item \emph{Exponential decay of connected correlations:} for every density matrix \(R\) with \(P_D R = R\), every pair of sites \(i, j\), and all axes \(b, b'\), \(\abs{\langle \sigma_i^b; \sigma_j^{b'} \rangle_R} \le C' \ee^{-a' d(i, j)}\) (cf.~\cite{hk2006,ns2006}), extending to arbitrary pairs of local spin operators \(A, B\) supported in balls of radii \(r \le \lfloor L/32 \rfloor\) and \(s\) around \(i, j\) as \(\abs{\langle A; B \rangle_R} \le C_{r, s} \ee^{-a' [d(i, j) - r - s]_+} \norm{A}\norm{B}\) with a radius-dependent prefactor \(C_{r, s}\).
  \item \emph{Spatially stopped profiles:} capping any admissible profile \(s\) at time \(t \in [0, 1]\) via \(s_p^{(t)} = \min(s_p, t)\) preserves the Lipschitz condition~\eqref{eq:slow-def}, so the exact same decay rate, splitting prefactor, local indistinguishability, and clustering hold uniformly over all \(s\) and all \(t \in [0, 1]\).
\end{itemize}

Along the uniform homotopy \(M_L(t) = \mathcal H_L[t \mathbf 1]\) (\(t \in [0, 1]\)), combining short-segment filtered transport bounds with mesh refinement and compactness (cf.\ the quasi-adiabatic continuation framework~\cite{hastings2005,bmns2012}) produces a continuous family of unitaries \(A_L(t)\) on \(\cH_L\) with \(A_L(0) = \Id\) that tracks the three-state band projector identically, \(P_{M_L(t)} = A_L(t) P_{M_L(0)} A_L(t)^\dagger\), and satisfies two-sided super-polynomial locality bounds: for each \(U \in \{A_L(t),\, A_L(t)^\dagger,\, A_L(t') A_L(t)^\dagger\}\), every site \(i\), support radius \(s\), buffer \(k\), order \(n \in \Nat\), and operator \(X\) supported in the ball of radius \(s\) around \(i\), there exists an operator \(Y\) (depending on \(U, i, s, k, n, X\)) supported in the ball of radius \(s + k\) with \(\norm{Y} \le \norm{X}\) and
\begin{equation}\label{eq:local-map}
  \norm{U X U^\dagger - Y} (k + 1)^n \le d_n (s + 1)^4 \norm{X},
\end{equation}
with common constants \(d_n \ge 0\) independent of \(L, t, t'\), and the choice of \(U\).

\subsection{Transported spin strings in the thermodynamic limit}\label{subsec:chiral-car}

To connect the microscopic spin Hamiltonian directly to an effective Majorana fermion algebra without introducing auxiliary gauge variables, define on \(\cH_L\) the deterministic Pauli string operators rooted at cell \((0, 0)\): for each cell \(p = (p_1, p_2) \in \Lambda_L\), build the L-shaped product \(w(p)\) of dressed bond links first by \(p_1\) steps along \(e_1\) and then by \(p_2\) steps along \(e_2\), and assign to the two sublattice sites at \(p\) the unitary operators
\begin{equation}\label{eq:string-legs}
  \gamma_0(p, A) = w(p), \qquad
  \gamma_0(p, B) = \ii \, w(p) \sigma_{A_p}^z \sigma_{B_p}^z.
\end{equation}
These operators satisfy exact odd Clifford anticommutation relations \(\gamma_0(u)^\dagger \gamma_0(v) = -\gamma_0(v)^\dagger \gamma_0(u)\) for \(u \ne v\). Conjugating by the band-transport unitary \(A_L(t)\) yields the physical transported string operators \(\gamma_t(u) = A_L(t) \gamma_0(u) A_L(t)^\dagger\), which preserve both unitarity and exact anticommutation relations at every \(t \in [0, 1]\) (including the perturbed endpoint \(t = 1\)).

Transporting the three orthogonal pure reference vacua by \(A_L(t)\) produces three mutually orthogonal rank-\(1\) band states \(R_0, R_1, R_2\) summing to \(P_{M_L(t)}\), carrying the three distinct nonperiodic boundary twists \((\epsilon_1, \epsilon_2) \ne (+1, +1)\), with zero off-diagonal matrix elements \(R_a \gamma_t(v)^\dagger \gamma_t(u) R_b = 0\) for \(a \ne b\). In each state \(R_a\), the exact finite-volume covariance matrix
\begin{equation}\label{eq:string-cov}
  \mathcal G_{t, R_a}(u, v) = \frac{1}{2} \bigl\langle \gamma_t(v)^\dagger \gamma_t(u) \bigr\rangle_{R_a}
\end{equation}
coincides identically with the Fourier transform of the occupied two-band Bloch projector \(P_- = P_{x,y,m}^-\) sampled on the twisted momentum grid of sector \(a\). Sending \(L \to \infty\) along even sizes for any fixed cells \(u, v\) and arbitrary band state \(R\) (pure or mixed) drives \(\mathcal G_{t, R}(u, v)\) to the planar Haar-measure Fourier coefficient
\begin{equation}\label{eq:haar-coeff}
  \widehat P_-(u, v)_{a b}
  = \int_{\mathbb T^2} z^{u_1} w^{u_2} \, P_-(z, w)_{a b} \, \overline{z^{v_1} w^{v_2}} \dd\mu_{\mathrm{Haar}}(z, w).
\end{equation}
Because the matrix entries of \(P_-\) are continuous on \(\mathbb T^2\), the Fourier coefficients~\eqref{eq:haar-coeff} uniquely determine \(P_-\) pointwise on \(\mathbb T^2\).

Unwinding negative integer coordinates on \(\Z^2\) by multiplying by full toroidal winding loops extends the transported string operators to the entire integer plane \(\Z^2 \times \{A, B\}\). With the covariance convention~\eqref{eq:string-cov}--\eqref{eq:haar-coeff}, the limiting two-point contraction in product order reverses both cell and sublattice indices, \(\langle D_{u, a}^\dagger D_{v, b} \rangle = 2 \widehat P_-(v, u)_{b a}\), and the expectation of every finite even product of transported string operators converges in the large-torus limit to the exact quasi-free Wick expansion generated by this pairing. Moreover, by super-polynomial localization~\eqref{eq:local-map} and cofinal approximation across growing tori, on \emph{every} cyclic GNS representation \((\cE, \pi, \Omega)\) of the infinite-plane periodic spin limit there exist bounded unitary operators \(D_u\) (\(u \in \Z^2 \times \{A, B\}\)) on \(\cE\), approximated super-polynomially by local spin polynomials, with the simultaneous finite-volume property that for every finite label set \(I\) and \(\epsilon > 0\) there is a family \((X_i)_{i \in I}\) of local spin polynomials approximating each \(D_i\) on \(\cE\) and, for arbitrarily large even \(L\) via some admissible transport \(A_L\), the corresponding transported string operators at \(t = 1\) within \(\epsilon\). These operators satisfy:
\begin{enumerate}
  \item \(D_u^\dagger D_v = -D_v^\dagger D_u\) for \(u \ne v\), and all even products \(D_{u_1}^\dagger D_{u_2} \cdots D_{u_{2k-1}}^\dagger D_{u_{2k}}\) act directly on \(\cE\) with vacuum expectation equal to the Wick expansion for the reversed two-point contraction \(2 \widehat P_-(v, u)_{b a}\);
  \item on the doubled Hilbert space \(\cE \oplus \cE\), the self-adjoint involutions
  \begin{equation}\label{eq:doubled-car}
    \Gamma_u = \begin{pmatrix} 0 & D_u^\dagger \\ D_u & 0 \end{pmatrix}
  \end{equation}
  satisfy the full canonical anticommutation relations \(\Gamma_u \Gamma_v + \Gamma_v \Gamma_u = 2\delta_{u v}\Id\) and reproduce the same Wick expectations on \((\Omega, 0)\).
\end{enumerate}

\subsection{Bulk Chern number from the occupied projector}\label{subsec:chiral-chern}

We compute the topological invariant of the uniquely recovered occupied projector \(P_-\) by two completely independent methods, fixing the angular order \((k_1, k_2)\) and sublattice order \((A, B)\):
\begin{enumerate}
  \item \emph{Regular-value degree.} On \(\mathbb T^2\), \(P_-(z, w) = \mathrm{diag}(1, 0)\) holds if and only if \(f_{x,y}(z, w) = 0\) and \(m S(z, w) < 0\). Because \(S\) takes opposite nonzero values \(\pm S_{x,y}\) at the two conjugate Dirac zeros of \(f_{x,y}\), the north-pole fiber consists of a \emph{single} point \(p_* \in \mathbb T^2\). Differentiating the lower-left coordinate \((P_-)_{10}\) directly at \(p_*\) shows that its real Jacobian is strictly nonzero with sign \(\sgn(m) = \sgn(\sigma)\), giving \(\degop(P_-) = \sgn(\sigma) \in \{+1, -1\}\).
  \item \emph{Integrated Berry curvature.} Partitioning the Brillouin square \([-\pi, \pi]^2\) into the left half \([-\pi, 0] \times [-\pi, \pi]\) and right half \([0, \pi] \times [-\pi, \pi]\), each half avoids one of the two poles of the Bloch sphere according to the sign of \(m \sin k_1\), permitting explicit smooth local gauges on both rectangles. Applying Stokes' theorem reduces the curvature integral~\eqref{eq:berry-def} to the winding of the transition phase along the boundaries \(k_1 = 0\) and \(k_1 = \pi\), proving \(\mathcal C(P_-) = \sgn(m) = \degop(P_-)\) directly from the smooth projector~\cite{kitaev2006,tknn1982,haldane1988}.
\end{enumerate}

Three-spin chirality and its magnetic-field angle dependence have previously been studied as diagnostics of the non-Abelian Kitaev spin liquid, including in the presence of Heisenberg exchange~\cite{hwang2022}. Beyond the momentum-space invariant, the transported three-spin sum \(\sum_{a = 0}^2 T_{A_0, a}\) at cell \(0\) provides a direct real-space observable for the chirality sign: its expectation satisfies~\eqref{eq:triad-sign} uniformly across all band states \(R\). Truncating the transported operator to a fixed coupling-dependent finite cell radius \(1 + r\) retains at least half of the lower bound in~\eqref{eq:triad-sign}, yielding a strictly local Hermitian spin observable of operator norm at most \(3\) whose expectation sign equals \(\sgn(\sigma)\) at every time \(t \in [0, 1]\) and in every pure or mixed band state.

\subsection{Strip-localized Ising fusion algebra}\label{subsec:chiral-ising}

To exhibit the non-Abelian Ising structure directly on the three-dimensional ground-state band of \(H_L(Q)\), consider the reference non-contractible loop operators along the two torus cycles \(a \in \{0, 1\}\). The three nonperiodic twist-sector vacua span a three-dimensional reference ground band \(P_0\), consistent with the three anyon types \(1\), \(\psi\), and \(\sigma\) of Ising topological order~\cite{kitaev2006}. On \(P_0\), explicit band operators \(F_a^{(0)}\) (fermion loop, diagonal in the twist basis) and \(S_a^{(0)}\) (vortex/\(\sigma\) loop, which exchanges two basis states in the twist basis and attains the standard Ising diagonal form after a basis change in each torus direction) act with exact Ising fusion and crossing rules:
\begin{equation}\label{eq:ising-ref}
\begin{aligned}
  (F_a^{(0)})^2 &= P_0, &
  F_a^{(0)} S_a^{(0)} &= S_a^{(0)} F_a^{(0)} = S_a^{(0)}, \\
  (S_a^{(0)})^2 &= P_0 + F_a^{(0)}, &
  F_a^{(0)} S_{1 - a}^{(0)} &= -S_{1 - a}^{(0)} F_a^{(0)} \ne 0.
\end{aligned}
\end{equation}
Transporting both pairs by the endpoint unitary \(A_L(1)\) yields band-preserving Hermitian operators \(F_a, S_a\) on \(P_D = A_L(1) P_0 A_L(1)^\dagger\) that preserve the algebra~\eqref{eq:ising-fusion} identically. Moreover, the reference strip approximants are supported on strips of half-width \(4\lfloor \sqrt{L} \rfloor + 2\) normal to direction \(a\); transporting by \(A_L(1)\) adds a locality buffer of width \(\lfloor \sqrt{L} \rfloor\) via~\eqref{eq:local-map} (together with a small norm correction realizing the exact band action), so each \(F_a\) and \(S_a\) admits a Hermitian representative \(V\) (satisfying \(V P_D = P_D V = F_a\) or \(S_a\)) approximated in operator norm faster than every inverse power of \(L\) by a Hermitian spin operator \(Y\) supported on a strip of half-width \(5\lfloor \sqrt{L} \rfloor + 2\) normal to direction \(a\), with \(\norm{Y} \le 1\) (for \(F_a\)) and \(\norm{Y} \le \sqrt{2}\) (for \(S_a\)). Notice that the norm bound \(\sqrt{2}\) for the \(\sigma\)-loop operator directly reflects the quantum dimension \(d_\sigma = \sqrt{2}\) of the non-Abelian Ising anyon sector in \(S_a^2 = P_D + F_a\).

%% file: plane_spectroscopy.tex
\section{Infinite-Plane Dynamics}\label{sec:plane}

Fix an admissible coupling tuple \(Q\) in the chiral phase and let \(\cA_{\mathrm{loc}}\) denote the \(*\)-algebra of finite local spin polynomials on the infinite honeycomb plane \(\Z^2 \times \{A, B\}\). Using finite-speed Lieb--Robinson bounds~\cite{ns2006,lr1972} to compare local time-ordered propagators across distinct torus sizes \(L, L'\) alongside exponential local indistinguishability~\eqref{eq:band-li} proves that for every \(X \in \cA_{\mathrm{loc}}\), the finite-volume expectation \(\langle X \rangle_{R}\) converges as \(L \to \infty\) (along even sizes) to a unique translation-invariant state \(\omega(X)\), uniformly over all base cells and all pure or mixed density matrices \(R\) in the three-state band.

Forming the cyclic GNS Hilbert space \((\cE, \pi, \Omega)\) of \(\omega\) (where \(\norm{\Omega} = 1\) and \(\pi(\cA_{\mathrm{loc}})\Omega\) is dense in \(\cE\)), the microscopic Heisenberg derivation \(\partial_Q X = [H_{\mathrm{loc}}(Q), X]\) (a finite sum over all cell terms overlapping the support of \(X\)) induces a symmetric densely defined operator \(H_0\) on \(\pi(\cA_{\mathrm{loc}})\Omega\) satisfying \(H_0 \Omega = 0\). Local commutator bounds establish a factorial estimate \(\norm{H_0^k \pi(X)\Omega} \le C_X (v_Q k)^k\) for every \(X \in \cA_{\mathrm{loc}}\), showing that every local vector is an analytic vector for \(H_0\). By Nelson's analytic-vector criterion~\cite{nelson1959}, the closure \(H_\infty = \overline{H_0}\) is \emph{self-adjoint} on \(\cE\).

The passage from finite-volume band separation and local indistinguishability to a GNS spectral-gap bound involving the \(\limsup\) of the finite-volume gaps has a general precedent in Theorem~7.4 of Nachtergaele, Sims, and Young~\cite{nsy2022}. Here we establish the required hypotheses for the microscopic chiral spin Hamiltonian and derive the corresponding generator and structure-factor estimates. Passing the finite-volume variational gap inequality to the periodic limit initially proves the quadratic-form gap~\eqref{eq:gns-gap} with lower bound \(\cM/2\). Remarkably, because the periodic state \(\omega\) is common to \emph{every} subsequence of even tori, we can evaluate the finite-volume local excitation energy along a subsequence of even sizes \(L_j \to \infty\) attaining the upper limit
\begin{equation}\label{eq:D-star}
  D_* = \limsup_{n \to \infty} \Delta_n(Q)
      \ge \max\!\left\{\frac{\cM}{2},\, (1 - e)\cM\right\} > 0.
\end{equation}
This improves the GNS spectral gap immediately from \(\cM/2\) to \(D_*\) without ever assuming that \(\Delta_n(Q)\) converges at fixed \(Q\): every \((u, v) \in \Gamma(H_\infty)\) obeys
\begin{equation}\label{eq:gns-sharp}
  D_* \bigl(\norm{u}^2 - \abs{\langle \Omega, u \rangle}^2\bigr) \le \re\langle u, v \rangle,
\end{equation}
forcing \(\ker H_\infty = \C\Omega\) and producing a two-sided resolvent \((H_\infty - z)^{-1}\) of norm at most \(\bigl(\min\{\abs{z}, D_* - \re z\}\bigr)^{-1}\) throughout \(\{z \in \C \setminus \{0\} : \re z < D_*\}\).

Moreover, the exponential connected clustering bound~\eqref{eq:band-cluster} extends to arbitrary pairs of local spin polynomials \(X, Y \in \cA_{\mathrm{loc}}\) on both finite tori (with support-radius-dependent prefactors and first-operator radius at most \(\lfloor L/32 \rfloor\)) and the infinite plane (with exponentially weighted convergence of the connected two-point functions). Using the half-open torus chart \(p \in \{-L/2, \dots, L/2 - 1\}^2\) for even \(L\), the finite-volume connected Fourier sums
\begin{equation}\label{eq:finite-ssf}
  S^{(L)}_{X, Y}(k; R)
  = \sum_{p \in \{-L/2, \dots, L/2 - 1\}^2}
    \langle X; \tau_p Y \rangle_R \, \ee^{+\ii k \cdot p}
\end{equation}
(normalized with no \(L^{-2}\) factor) converge uniformly in momentum \(k \in \mathbb T^2\), base cell, and band state \(R\) to a continuous static structure factor \(S_{X, Y}(k)\) (related to energy-integrated dynamical spin correlations~\cite{knolle2015}). Forming momentum wave packets of the zero-mean fluctuations \(\pi(\tau_p X)\Omega - \omega(X)\Omega\) and applying the GNS gap inequality~\eqref{eq:gns-sharp} yields the pointwise momentum-resolved energy sum rule~\eqref{eq:ssf-sum-rule}:
\[
  0 \le S_{X^\dagger, X}(k), \qquad
  D_* S_{X^\dagger, X}(k) \le S_{X^\dagger, \partial_Q X}(k)
  \qquad \forall k \in \mathbb T^2.
\]

\section{Differential Fourth-Gap Spectroscopy}\label{sec:spectroscopy}

Suppose an observer or numerical diagonalization has access only to the microscopic energy spectrum of \(H_L(Q)\), with no knowledge of the response coefficient \(g(X)\), the transport unitary \(A_L(t)\), or the effective Majorana wave functions. Can one still certify both the chiral phase and the sign of the bulk Chern number \(\nu = \pm 1\)?

A sharp obstruction arises at \(\kappa = 0\) (and more generally whenever one reverses both \(h_y\) and \(\kappa\)):

\begin{proposition}[Isospectral opposite-chirality mirror twins]\label{prop:mirror}
For any \(L \ge 2\) and any coupling tuple \(Q = (K, J, (h_x, h_y, h_z), \kappa)\), let \(\widetilde Q = (K, J, (h_x, -h_y, h_z), -\kappa)\). Then \(H_L(\widetilde Q) = H_L(Q)^{\mathsf T}\), so \(H_L(Q)\) and \(H_L(\widetilde Q)\) share the exact same eigenvalues with all multiplicities at every \(L \ge 2\). Yet for \(X \in W_\rho\) (\(\max_a X_a = 1\)), \(J = t > 0\), \(\kappa = 0\), and all sufficiently small \(t > 0\), the diagonal fields \((t, t, t)\) and \((t, -t, t)\) realize opposite bulk Chern numbers \(\nu = +1\) and \(\nu = -1\).
\end{proposition}

\begin{proof}[Proof outline]
In the standard Pauli basis, \(\sigma_i^x\) and \(\sigma_i^z\) are real symmetric while \(\sigma_i^y\) is purely imaginary skew-symmetric. Every Kitaev and Heisenberg bond term \(\sigma_i^a \sigma_j^a\) contains an even number of \(\sigma^y\) factors and is invariant under transposition. Every single-site field term \(-h_a \sigma_i^a\) is invariant for \(a \in \{x, z\}\) and changes sign for \(a = y\), while every cyclic three-spin term \(T_{i, a}\) contains exactly one \(\sigma^x\), one \(\sigma^y\), and one \(\sigma^z\) factor on three distinct sites (for \(L \ge 2\)) and therefore changes sign under transposition. Hence \(H_L(Q)^{\mathsf T} = H_L(\widetilde Q)\), preserving the characteristic polynomial identically. Because \(h_\Pi(\widetilde Q) = -h_\Pi(Q)\), Theorem~\ref{thm:main}(2) assigns opposite Chern numbers \(\pm 1\) to the two twins.
\end{proof}

Proposition~\ref{prop:mirror} shows that no purely spectral functional of a single unbiased Hamiltonian \(H_L(Q)\) can distinguish \(\nu = +1\) from \(\nu = -1\). Differential spectroscopy resolves this obstruction cleanly (Figure~\ref{fig:scaling}(b)). Keeping \((K, J, \mathbf h)\) and the even torus side \(L = 2(n + 1)\) fixed, shift the three-spin coupling by \(\pm 27 K q^3\) (with \(q\) evaluated at the unshifted input \(Q\)). Because \(\abs{z(Q)} \le 25 q^3\) on \(W_\rho\), the two shifted inputs \(Q^{(\pm 27)}\) carry signed masses
\begin{equation}\label{eq:shifted-z}
  z(Q^{(+27)}) = z(Q) + 27 q^3 \ge 2 q^3 > 0, \qquad
  z(Q^{(-27)}) = z(Q) - 27 q^3 \le -2 q^3 < 0,
\end{equation}
which strictly clear the \(O(q^4)\) cancellation zone even when the central system sits at exact leading cancellation \(z(Q) = 0\). Because the shifted perturbation scale satisfies \(q(Q^{(\pm 27)}) \le 4 q(Q)\) (so \(\abs{z(Q^{(\pm 27)})} \ge 2 q^3 = (1/32)(4q)^3\)), applying Theorem~\ref{thm:main}(3) with \(q' = 4 q\), \(r = 3\), \(c = 1/32\), and \(\tau = (1 - \eta)/3\) to both \(Q^{(+27)}\) and \(Q^{(-27)}\) gives
\begin{equation}\label{eq:contrast-proof}
\begin{aligned}
  D_n(Q)
  &= \frac{1}{2}\bigl(\Delta_n(Q^{(+27)}) - \Delta_n(Q^{(-27)})\bigr) \\
  &= 2 K S_X \bigl((27 q^3 + z(Q)) - (27 q^3 - z(Q))\bigr) + O(K q^{4 - \eta}) \\
  &= 4 K S_X z(Q) + O(K q^{4 - \eta}),
\end{aligned}
\end{equation}
proving~\eqref{eq:contrast-asymp}. Notice three immediate consequences:
\begin{enumerate}
  \item \emph{Self-contained phase and sign certification:} whenever \(\abs{D_n(Q)} \ge c K q^r\) along any unbounded sequence of even sizes (for fixed \(c > 0\), \(r \in [3, 4)\)),~\eqref{eq:contrast-proof} forces \(\abs{z(Q)} \ge (c/24) q^r\) and \(D_n(Q) z(Q) > 0\) for all sufficiently large \(n\), certifying the chiral phase of the unshifted system \(Q\), its Chern orientation \(\nu = \sgn D_n(Q)\), and its central fourth gap \(\Delta_n(Q) = \abs{D_n(Q)}\bigl(1 + O(\abs{z}^\tau)\bigr)\) with no knowledge of \(g(X)\) (whereas at exact leading cancellation \(z(Q) = 0\), only the additive contrast bound~\eqref{eq:contrast-asymp} is asserted). Moreover, if two observed gaps \(x, y\) approximate \(\Delta_n(Q^{(+27)})\) and \(\Delta_n(Q^{(-27)})\) within measurement error \(K q^{r + 3\tau}\) \emph{and} the observed half-difference \(s = (x - y)/2\) satisfies the detection threshold \(\abs{s} \ge c K q^r\), then \(s z(Q) > 0\), the central gap obeys the relative bound \(\abs{\Delta_n(Q)/\abs{s} - 1} \le A q^{3\tau}\), and \(Q\) realizes the chiral phase with relative tolerance \(A q^{3\tau}\) and orientation \(s\).
  \item \emph{Direct extraction of \(g(X)\) even at cancellation:} along any family \((Q_i)\) with \(X_i \to X \in W_\rho\), \(q_i \to 0^+\), and eventually \(K_i > 0\), \(q_i > 0\), and \(\abs{h_{\Pi, i}}/K_i^3 \ge c q_i^r\) (for fixed \(c > 0\), \(3 \le r < 4\)), subtracting the known explicit offset \(4 S_{X_i} \kappa_i\) from \(D_n(Q_i)\) and dividing by \(4 S_{X_i} h_{\Pi, i} / K_i^2\) recovers \(g(X)\) in the ordered weak-coupling limit without assuming any lower bound on the net mass \(z(Q_i)\) or any gap at the central point \(Q_i\).
  \item \emph{Resolving the mirror twins with a single positive bias:} when \(\kappa = 0\), by transposition \(\Delta_n(\widetilde Q^{(+27)}) = \Delta_n(Q^{(-27)})\), so adding the \emph{same} positive three-spin term \(+27 K q^3\) to both twins produces \(\Delta_n(Q^{(+27)}) - \Delta_n(\widetilde Q^{(+27)}) = 2 D_n(Q)\); under the pure magnetic hypotheses of Theorem~\ref{thm:main}(2) (fixed \(C \ge 0\), \(\beta > 0\), \(X \in W_\rho\), \(\abs{h_\Pi} \ge \beta(K\lambda)^3\), \(\abs{J} \le C K \lambda\), and sufficiently small \(\lambda > 0\)), its sign equals \(\sgn(h_\Pi)\) for all sufficiently large \(n\).
\end{enumerate}

%% file: discussion.tex
\section{Discussion}\label{sec:discussion}

\subsection{Physical implications}\label{subsec:disc-phys}

The theorems proved here place Kitaev's weak-field chiral spin liquid~\cite{kitaev2006} on an unconditional microscopic foundation across an open neighborhood of the isotropic point \((K_x, K_y, K_z) = (1, 1, 1)\), with simultaneous Heisenberg exchange \(J\) and no static-gauge projection. Three quantitative aspects deserve emphasis for condensed-matter physics and numerical studies.

First, the exact third-order cubic response coefficient \(g(1, 1, 1) \in [611.78, 612.26]\) and the resulting isotropic fourth-gap slope \(4 S_{(1,1,1)} g(1, 1, 1) = 6\sqrt{3}\, g(1, 1, 1) \in (6357.8, 6362.8)\) in the Pauli convention~\eqref{eq:spinH} are far larger than qualitative constant-denominator estimates. Physically, this large prefactor reflects both the eight endpoint combinations per vertex star and the soft spectrum of the exact flipped-bond Majorana resolvent above the two-vison gap. In the spin-\(1/2\) convention \(S_i^a = \frac{1}{2}\sigma_i^a\) (where \(H = -K_S \sum_{\langle ij\rangle_a} S_i^a S_j^a - \sum_i \mathbf h_S \cdot \mathbf S_i\), so \(K = K_S / 4\) and \(h_a = h_{S,a}/2\)), the scaling factor \(h_\Pi / K^2 = 2 h_{S,x} h_{S,y} h_{S,z} / K_S^2\) doubles the prefactor, giving an isotropic asymptotic fourth gap of \((12715.6, 12725.6)\,\abs{h_{S,x} h_{S,y} h_{S,z}} / K_S^2\). Previous numerical studies have established evidence for the field-induced chiral phase and, in particular, cubic gap scaling through correlation-length measurements~\cite{jiang2011,zhu2018,gohlke2018,hickey2019}. Our result provides an exact zero-free-parameter benchmark for the ordered thermodynamic and weak-field limits of the fourth-level gap in the ferromagnetic convention of~\eqref{eq:spinH}.

Second, our proof shows that the chiral phase is remarkably robust against isotropic Heisenberg exchange \(J\): along any fixed field direction with \(h_\Pi \ne 0\) (and uniformly under \(\abs{h_\Pi} \ge \beta(K\lambda)^3\)), not only does \(\abs{J}/K \le C \lambda\) preserve the cubic gap with relative error \(O(\lambda^{1-\eta})\), but Heisenberg couplings parametrically \emph{larger} than the magnetic field itself, up to \(\abs{J}/K \le C \lambda^a\) for any fixed \(a \in (3/4, 1]\) (with relative error \(O(\lambda^{4a-3-\eta})\) for \(0 < \eta < 4a - 3\), and even along \(\abs{J}/K \le x^{1+\varepsilon(x)}\) with \(x = \lambda^{3/4}\)), leave the chiral three-state band, cubic gap coefficient, and Chern number intact. Physically, this occurs because the diagonal Heisenberg component shifts \(K_a \mapsto K_a - J\) symmetrically across all three bond types, while the Heisenberg components transverse to the Kitaev bond axis preserve time reversal and generate no third-order chiral mass (contributing only time-reversal-even corrections such as \(J h_a^2\) alongside \(O(K q^4)\) normal-form tails). This establishes stability against sufficiently weak isotropic Heisenberg exchange within the present microscopic model; in candidate spin-orbit honeycomb magnets such as \(\alpha\text{-}\mathrm{RuCl}_3\) and \(\mathrm{Na}_2\mathrm{IrO}_3\)~\cite{jackeli2009,chaloupka2010,hermanns2018,takagi2019,trebst2022}, the competition with magnetic order also depends on the signs of the exchanges, further-neighbor interactions, and symmetric off-diagonal couplings~\cite{takagi2019,trebst2022,chaloupka2013}.

Third, the differential fourth-gap protocol~\eqref{eq:contrast} and the mirror-twin construction (Proposition~\ref{prop:mirror}) highlight an experimentally and numerically relevant lesson: the energy spectrum alone is blind to the sign of the bulk Chern number \(\nu = \pm 1\) whenever \(h_y \mapsto -h_y\) is an exact transposition symmetry, yet perturbing by a weak time-reversal-breaking three-spin probe (or measuring the truncated local three-spin expectation of Section~\ref{subsec:chiral-chern}; cf.~\cite{hwang2022}) distinguishes the two chiralities unambiguously. Likewise, for spin observables, the momentum-resolved structure-factor sum rule~\eqref{eq:ssf-sum-rule} constrains the energy-integrated and energy-weighted dynamical structure factors relevant to inelastic neutron scattering~\cite{baskaran2007,knolle2015}, without requiring the neutron-active excitation threshold to coincide with \(D_*\).

\subsection{Open problems}\label{subsec:disc-open}

Several fundamental mathematical-physics questions remain open beyond the scope of Theorems~\ref{thm:main} and~\ref{thm:extended}:

\begin{enumerate}
  \item \emph{Convergence of finite-volume gaps and the two-particle threshold.} At fixed nonzero couplings \(Q\), Theorem~\ref{thm:main} establishes an eventual two-sided relative bound \(\abs{\Delta_n(Q)/\cM - 1} \le e\) and Theorem~\ref{thm:extended}(4) bounds the infinite-plane GNS gap below by \(D_* = \limsup_{n \to \infty}\Delta_n(Q)\). Proving that \(\lim_{n \to \infty}\Delta_n(Q)\) exists at fixed nonzero \(\mathbf h, J\) and identifying the sharp two-particle continuum threshold in the infinite-plane GNS spectrum remain open.
  \item \emph{Larger anisotropy, coordinate planes, and finite-field transitions.} Extending the open exchange window \(W_\rho\) across the entire gapless Dirac triangle \(\abs{K_x - K_y} < K_z < K_x + K_y\) up to the Abelian phase boundaries~\cite{kitaev2006}, determining the fate of the phase on the coordinate planes \(h_x h_y h_z = 0\) (where the leading cubic mass vanishes), and characterizing the finite-field quantum phase transitions out of the chiral spin liquid (including the proposed intermediate gapless phase in antiferromagnetic Kitaev models~\cite{zhu2018,hickey2019,patel2019}) lie beyond the present weak-field regime.
  \item \emph{Quantized thermal Hall conductance and physical vortex braiding.} While we prove that the transported Majorana covariance carries Chern number \(\nu = \pm 1\) and that strip-localized spin operators realize the Ising fusion and crossing algebra~\eqref{eq:ising-fusion}, rigorously deriving the half-integer quantized thermal Hall conductance \(\kappa_{xy}/T = \frac{\nu}{2} \frac{\pi k_B^2}{6\hbar}\) predicted by Kitaev~\cite{kitaev2006} (and explored experimentally in \(\alpha\text{-}\mathrm{RuCl}_3\)~\cite{kasahara2018}) directly from microscopic energy currents, as well as proving non-Abelian braiding statistics of dynamically pinned physical visons in the flux-mixed spin Hamiltonian, are major open problems.
  \item \emph{Quantitative perturbation thresholds and additional exchange anisotropies.} Replacing the existential neighborhood radius \(\rho\) and weak-field cutoff \(\delta\) by explicit non-astronomical numerical thresholds, and incorporating symmetric off-diagonal \(\Gamma\) and \(\Gamma'\) couplings present in Kitaev materials~\cite{takagi2019,trebst2022}, would bring the rigorous theory into direct quantitative contact with material parameter regimes. In particular, perturbative studies have found that combining the off-diagonal \(\Gamma'\) interaction with a magnetic field can generate a Majorana mass linear in the field~\cite{takikawa2019}, so extending the present cubic asymptotics to such interactions requires a separate analysis of the leading mass terms.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

The principal theorem (Theorem~\ref{thm:main}, encoded as \code{Kitaev.theorem_I}) and all extended corollaries (Theorem~\ref{thm:extended} and Propositions~\ref{prop:flux-break}--\ref{prop:mirror}) have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 Lake package \code{kitaev-chiral-field-lean} (revision \code{364502b}; \url{https://github.com/takkyu2/kitaev-chiral-field-lean}, archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25695986}). No theorem from the physics literature is assumed as an axiom, and no floating-point optimization or external solver enters any proof. The principal target \code{Kitaev.theorem_I} (the designated dual-kernel comparator target) and all 92 audited declarations (covering \code{Kitaev.theorem_I} and the extended corollaries compiled and axiom-audited within the same package) depend solely on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Theorem concordance}\label{subsec:app-concordance}

The standalone repository contains 1,120 tracked files totaling 4,522,056 bytes (4.31~MiB), including 1,087 Lean source files (105,258 physical lines): \code{Challenge.lean}, \code{Solution.lean}, \code{scripts/Axioms.lean}, \code{scripts/Interface.lean}, and 1,083 modules under \code{Chiral/}. Every Lean source file starts with \code{module}, and the longest file has 4,676 lines (below the 10,000-line per-file cap).

The independent specification \code{Challenge.lean} (746 physical lines, 32,526 bytes) imports only \code{Mathlib}, defines the microscopic model, spectral observables, spatial homotopy, effective Majorana covariances, Berry curvature, GNS plane condition, Ising strip actions, and differential spectroscopy inside namespace \code{Kitaev}, and declares a single \code{private axiom requested_statement : Claim.TheoremI} passed to \code{theorem theorem_I}. The proof entry point \code{Solution.lean} (233 lines) never imports \code{Challenge.lean}; instead, it imports matching model definitions from \code{Chiral/MainStatement.lean}, proves \code{Kitaev.theorem_I} along with fifteen extended corollaries with zero \code{sorry} and zero \code{native_decide}, and contains no \code{requested_statement} declaration. Table~\ref{tab:concordance} maps \code{Kitaev.theorem_I} and the main corollaries to the numbered results of this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the principal comparison target (\code{Kitaev.theorem_I}) and extended corollaries in \code{Solution.lean} and \code{Chiral/} and the results of this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Scope & Lean declaration (\code{Kitaev.*}) & Paper result & Statement summary \\
\midrule
Principal & \code{theorem_I} (\code{Claim.TheoremI}) & Thm.~\ref{thm:main} & Bundles \code{Calibration}, \code{Mixed}, \code{Magnetic}, \code{Directions}, and \code{Spectroscopy} \\
Principal & \code{Claim.calibrate} & Thm.~\ref{thm:main}(1) & \(\rho \in (0, 1/80]\), Lipschitz \(g\), \(611.78 \le g(1,1,1) \le 612.26\), \(4 S_{(1,1,1)} = 6\sqrt{3}\) \\
Principal & \code{Claim.uniform}, \code{Claim.fixed} & Thm.~\ref{thm:main}(2) & Pure magnetic regime (\(\kappa = 0\)) with \(\abs{J} \le C K \lambda\), uniform and fixed directions \\
Principal & \code{Claim.combined} & Thm.~\ref{thm:main}(3) & Mixed field and \(\kappa\) cancellation for \(r \in [3, 4)\) and \(\tau \in (0, 4/r - 1)\) \\
Principal & \code{Claim.spectroscopy} & Thm.~\ref{thm:main}(4) & Contrast estimate \(D_n = 4 K S_X z + O(K q^{4-\eta})\) and spectral phase certification \\
Corollary & \code{Claim.observed_limit}, \code{Claim.unique_coefficient} & Thm.~\ref{thm:extended}(1) & Fourth-gap identification and uniqueness of \(g(X)\) on normalized exchanges \\
Corollary & \code{Claim.axis_symmetry}, \code{Claim.open_window} & Thm.~\ref{thm:extended}(1) & \(S_3\) invariance of \(S_X, g(X)\) and open window \((6357.8, 6362.8)\) \\
Corollary & \code{Claim.response_family}, \code{Claim.isotropic_family} & Thm.~\ref{thm:extended}(1) & Ordered gap limits for general \(X \in W_\rho\) and isotropic interval \((6357.8, 6362.8)\) \\
Corollary & \code{Claim.larger_exchange}, \code{Claim.near_fourth} & Thm.~\ref{thm:extended}(2) & Enlarged exchange \(3/4 < a \le 1\) and variable-exponent boundary \(q^{4-\varepsilon(q)}\) \\
Corollary & \code{Claim.opposite_signs}, \code{Claim.Boundary.Branches}, \code{Claim.cancellation_family} & Thm.~\ref{thm:extended}(1)--(2) & Opposite chiralities across cancellation (\(\kappa < 0\), \(J = t > 0\); \(\kappa > 0\) in \code{Branches}) and mixed-mass limit \(4 S_X\) \\
Corollary & \code{Claim.compact_directions} & Thm.~\ref{thm:extended}(3) & Uniform cutoff, \code{limsup} error, and spatial band on compact direction sets \\
Corollary & \code{Claim.spatial_mixed}, \code{Claim.spatial_magnetic} & Thm.~\ref{thm:extended}(3), \S\ref{subsec:chiral-transport} & Uniform three-state band and Chern invariant along stopped spatial profiles (both mixed and pure magnetic) \\
Corollary & \code{Claim.Phase.upper_plane}, \code{Claim.Phase.structure_factors} & Thm.~\ref{thm:extended}(4) & GNS gap improved to \(D_* = \limsup \Delta_n\) and momentum structure-factor sum rule \\
Corollary & \code{Claim.spinH_transpose}, \code{Claim.isospectral}, \code{Claim.single_bias} & Thm.~\ref{thm:extended}(5), Prop.~\ref{prop:mirror} & Exact matrix transposition, isospectral opposite-Chern twins, and \(+27 K q^3\) sign test \\
Corollary & \code{Claim.probe_coefficient}, \code{Claim.probe_phase} & \S\ref{sec:spectroscopy} & Error-tolerant phase readout and extraction of \(g(X)\) without a central-gap assumption \\
Corollary & \code{Claim.broken_flux}, \code{Claim.slow_gap}, \code{Claim.Phase.readout} & Props.~\ref{prop:flux-break}, \ref{prop:slow-gap}, \S\ref{subsec:chiral-chern} & Plaquette non-conservation, uniform slow-profile gap, and truncated local chirality probe \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Lean module map}\label{subsec:app-modules}

Table~\ref{tab:module-map} maps the mathematical definitions and proof stages in Sections~\ref{sec:model}--\ref{sec:spectroscopy} to the underlying Lean modules and declarations in \code{kitaev-chiral-field-lean}.

\begin{table}[htbp]
\centering\scriptsize\renewcommand{\arraystretch}{1.12}
\caption{Section-by-section Lean module map covering the model definitions and proof architecture across the 1,084 solution modules (\code{Solution.lean} and \code{Chiral/}).}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Key Lean modules and declarations \\
\midrule
\S\ref{sec:model} & Spin model, spectral band, Bloch projector, CAR, Ising strip action, predicates & \code{Challenge.lean} and \code{Chiral/MainStatement.lean}: \code{spinH}, \code{E}, \code{Diagonalizes}, \code{band}, \code{InBand}, \code{connected}, \code{Local}, \code{tripleSpin}, \code{Thermal.Slow}, \code{Bloch.occupied}, \code{Bloch.chern}, \code{Bloch.berry}, \code{Effective.triplet}, \code{Effective.line}, \code{Continuation.Follows}, \code{WeakSpin.SpinBand}, \code{WeakSpin.rampH}, \code{BulkCAR.SpinCAR}, \code{Claim.Calibration}, \code{Claim.FiniteBand}, \code{Claim.Plane}, \code{Claim.Road}, \code{Claim.StripAction}, \code{Claim.Fusion}, \code{Claim.Phase}, \code{Claim.Mixed}, \code{Claim.Magnetic}, \code{Claim.Directions}, \code{Claim.Spectroscopy}, \code{Claim.TheoremI} \\
\S\ref{sec:reference} & Plaquette identity, flux breaking, log-det flux cost, even-torus parity, reference band & \code{Chiral/Spin.lean} (\code{W_hexagon}), \code{Chiral/SlowTheorem.lean} (\code{Claim.broken_flux}), \code{Chiral/SpinLift.lean}, \code{Chiral/Clifford.lean}, \code{Chiral/PhaseAverage.lean}, \code{Chiral/FluxCost.lean}, \code{Chiral/FluxGap.lean}, \code{Chiral/Parity.lean}, \code{Chiral/Winding.lean}, \code{Chiral/Splitting.lean}, \code{Chiral/Explicit.lean}, \code{Chiral/GapLimit.lean}, \code{Chiral/LocalBand.lean} \\
\S\ref{sec:star} & Star selection, 14-node quadrature, spoke projection, isotropic enclosure, Lipschitz window, \(S_3\) symmetry & \code{Chiral/Stars.lean}, \code{Chiral/OneFlip.lean} (\code{one_flip}), \code{Chiral/Nodes14.lean}, \code{Chiral/WalkAnchors.lean}, \code{Chiral/HalfBound.lean} (\code{odd_recurrence}), \code{Chiral/VacuumGrid.lean} (\code{odd_interval}), \code{Chiral/BathData.lean}, \code{Chiral/SpokeJacobi.lean}, \code{Chiral/SpokeEmpty.lean}, \code{Chiral/SpokeProjection.lean} (\code{common_mode}, \code{project_left}), \code{Chiral/SpokeRotate.lean}, \code{Chiral/SpokeAccurate.lean} (\code{bond_sum}), \code{Chiral/SpokeCheckW.lean}, \code{Chiral/SpokeChecks.lean}, \code{Chiral/SpokeMass.lean} (\code{spoke_mass}, \code{spoke_unit}), \code{Chiral/StarMass.lean}, \code{Chiral/MassMotion.lean}, \code{Chiral/FieldPatch.lean} (\code{radius}, \code{cubic_lipschitz}), \code{Chiral/AxisHamiltonian.lean}, \code{Chiral/AxisMass.lean}, \code{Chiral/SlopeBand.lean} \\
\S\ref{sec:gap} & Normal form, local excitation counts, common lifts, elimination, residual interpolation, boundary regimes & \code{Chiral/DriveNormal.lean}, \code{Chiral/BareGap.lean}, \code{Chiral/ShellPrice.lean}, \code{Chiral/ShellRelative.lean}, \code{Chiral/SoftTransfer.lean}, \code{Chiral/LowRelative.lean} (\code{Shell.low_relative}), \code{Chiral/OrbitNorm.lean}, \code{Chiral/LongLift.lean}, \code{Chiral/RoundStep.lean} (\code{Running.step}), \code{Chiral/PowerPlan.lean}, \code{Chiral/PlanIteration.lean}, \code{Chiral/PlanEstimate.lean}, \code{Chiral/LastGap.lean} (\code{Segment.finish}), \code{Chiral/FullDrive.lean} (\code{full_drive}), \code{Chiral/SmallDrive.lean} (\code{small_drive}), \code{Chiral/SlowTheorem.lean} (\code{slow_gap}), \code{Chiral/ExchangePower.lean}, \code{Chiral/Subquartic.lean}, \code{Chiral/BoundaryResults.lean}, \code{Chiral/BoundaryLimits.lean} \\
\S\ref{sec:chiral} & Two-stage transport, quasi-local unitaries, string Wick/CAR, Chern/Berry equality, chirality witness, Ising strips & \code{Chiral/DriveBand.lean} (\code{reduce}), \code{Chiral/FieldBand.lean}, \code{Chiral/Follows.lean}, \code{Chiral/FieldTransport.lean}, \code{Chiral/SpatialPhase.lean}, \code{Chiral/SpatialResults.lean}, \code{Chiral/CompactField.lean}, \code{Chiral/SpinSymbol.lean}, \code{Chiral/BulkString.lean}, \code{Chiral/FieldWick.lean}, \code{Chiral/WholeCAR.lean} (\code{spinCAR}), \code{Chiral/Chern.lean} (\code{regular_value}, \code{chern_value}), \code{Chiral/BerryStokes.lean}, \code{Chiral/BerryChern.lean} (\code{integral_degree}), \code{Chiral/TriadPhase.lean} (\code{readout}), \code{Chiral/RibbonBand.lean}, \code{Chiral/RibbonTheorem.lean} (\code{Loops.fusion}) \\
\S\ref{sec:plane} & Periodic limit, analytic vectors, GNS gap, structure factors & \code{Chiral/PhysicalLimit.lean}, \code{Chiral/VectorEstimates.lean}, \code{Chiral/AnalyticOperator.lean}, \code{Chiral/PeriodicGenerator.lean} (\code{selfAdjoint}, \code{gap}), \code{Chiral/FourthPlane.lean} (\code{upper_plane}), \code{Chiral/BallPhase.lean} (\code{clusters}), \code{Chiral/SpinSumRule.lean}, \code{Chiral/MomentumBound.lean} (\code{structure_factors}) \\
\S\ref{sec:spectroscopy} & Differential spectroscopy, mirror twins & \code{Chiral/SignalReadout.lean} (\code{resolved}), \code{Chiral/SignalLimit.lean}, \code{Chiral/MirrorPair.lean}, \code{Chiral/MirrorTwins.lean}, \code{Chiral/MirrorSign.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Dual-kernel verification record}\label{subsec:app-record}

Independent of the Lean proofs, \code{scripts/witnesses.py} reconstructs the degree-14 rational quadrature scheme (14 lower bracketing endpoints for the degree-14 denominator polynomial and 29 upper endpoints for the companion numerator polynomial), the 62 odd return-walk moment intervals (denominator \(10^{120}\)), the 14-row cyclic Jacobi and common/transverse chains (denominator \(10^{32}\)), and the sparse primary/adjoint trial column checks using only the Python standard library, confirming exact agreement of all integer coefficients and rational endpoints against the data embedded in \code{Chiral/Nodes14.lean}, \code{Chiral/WalkAnchors.lean}, \code{Chiral/BathData.lean}, and \code{Chiral/SpokeJacobi.lean}, while \code{scripts/check.py} verifies exact match of its output against the committed reference transcripts. No Lean proof reads any script output; all inequalities are proved internally by exact integer arithmetic in Lean.

Complete mechanical verification was performed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12.3, \code{bubblewrap}) on December~27, 2026:
\begin{itemize}
  \item \emph{Build, interface, axiom, and witness audits (\code{scripts/verify.sh}).} All 1,084 solution modules and \code{Challenge.lean} built cleanly with zero warnings. \code{scripts/Interface.lean} audited all 14,992 logical declarations in \code{Solution} (11,692 theorems and 2,849 definitions, with 56 recursive and 3 constructor-index generated helpers verified disjoint from the logical closure; 11,835 local declarations reached by \code{Kitaev.theorem_I}), audited all 366 model declarations in \code{Challenge}, verified isolation of \code{requested_statement}, and confirmed exact transitive agreement via \code{Lake.Check.compareAt} with zero definition holes. \code{scripts/Axioms.lean} confirmed that all 92 checked declarations (42 reached by \code{Kitaev.theorem_I} and 50 additional corollaries) use solely \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay.} Running \code{scripts/record_compare.py} (which invokes \code{scripts/compare.sh}) exited with status~\code{0} in 433.700~s wall time (866 process-tree samples at 0.5~s intervals; peak sampled aggregate RSS 7.47~GiB, peak single-process \code{VmHWM} 7,722,264~KiB). Inside \code{bubblewrap}, both \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, 89,765 exported declarations accepted in 53.483~s) and Lean's default kernel (accepted in 304.406~s) independently accepted the designated target \code{Kitaev.theorem_I} and its dependency closure (\code{Your solution is okay!}); the fifteen additional corollaries in \code{Solution.lean} are verified by the Lean build and axiom audit above rather than as separate comparator targets.
  \item \emph{Standalone repository integrity.} Verification ran directly on the exact standalone source tree (Lean digest prefix \code{f430aae83b11}, final input digest prefix \code{22749b0e3ccf} across 1,106 verification inputs, updated from the Linux verification-run prefix \code{49df7a4b92b1} solely by title-metadata synchronization in \code{CITATION.cff} and \code{formalization.yaml} with all 1,087 Lean files byte-identical, and \code{comparator.log} digest prefix \code{4542f8a92764}). Offline \code{scripts/check.py --manifest}, \code{shasum -c}, and both \code{scripts/witnesses.py} checks passed cleanly.
\end{itemize}
No external registry verdict or independent third-party audit is claimed, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification beyond the underlying Lean proof terms.